\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,enumitem,needspace,booktabs}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperAuthor}{Márton Hraboczki}
\date{January 1, 2027}

\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 8pt
  \ifdefempty{\PaperAuthor}{}{{\large\PaperAuthor\par}\vskip 3pt}%
  \ifx\@date\@empty\else{\normalsize\@date\par}\fi
  \endgroup\vskip 7pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14}{17}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{12}{15}\selectfont\bfseries\raggedright}}
\makeatother
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent\AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ques}[thm]{Question}

\theoremstyle{result}
\newtheorem{main}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\allowdisplaybreaks
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{defn,lem,thm,prop,cor,ques,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}

\newcommand{\metadata}[2]{%
\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent\textit{MSC 2020.} #1\par
\smallskip\noindent\textit{Keywords.} #2\par
\endgroup}
\newcommand{\frontcontents}{%
\pdfbookmark[1]{Contents}{contents}
\begingroup\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}\tableofcontents\endgroup
\clearpage}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}%
\noindent\emph{#1.}\enspace\ignorespaces}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
pdflang={en}}
\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for critical review and local corrections.}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Loc}{\operatorname{Loc}}
\newcommand{\Fin}{\mathsf F}
\newcommand{\G}{\mathsf G}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Ss}{\mathcal S}
\newcommand{\BP}{\mathrm{BP}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Ac}{\mathcal A}
\newcommand{\BB}{\mathcal B}
\newcommand{\su}{\operatorname{supp}}
\newcommand{\Pp}{\mathbb P}
\newcommand{\K}{\mathcal K}
\newcommand{\GCH}{\mathsf{GCH}}
\newcommand{\forces}{\Vdash}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\sm}{\wedge}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newcommand{\proofpart}[1]{\par\Needspace{5\baselineskip}\addvspace{9pt}%
\noindent\textbf{#1}\par\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\LL}{\mathcal L}

\hypersetup{pdftitle={The independence of cohomological localization of spectra from ZFC},pdfauthor={\PaperAuthor},pdfdisplaydoctitle=true}
\begin{document}
\title{The independence of cohomological localization\\[2pt] of spectra from ZFC}
\maketitle
\markboth{Cohomological localization of spectra}{Prediction and linear uniformization}
\begin{summarytext}
Assuming the consistency of $\ZFC$, we show that the existence of
localization for every generalized cohomology theory on spectra is
independent of $\ZFC+\GCH$. In the constructible universe, the
$E^*$-acyclics are generated by those of size at most
$\aleph_0+|\pi_*E|$. In a forcing extension, unique linear
uniformization yields a countable coefficient $E$ for which a spectrum
with degreewise finite homotopy admits no weak coreflection into the
$E^*$-acyclics. In an intermediate model all cohomological localizations
exist, yet the same construction gives a nonhomological acyclic class.
Hovey's conjecture for countable coefficients is also independent.
On spaces this coefficient detects precisely the mod-$2$ homology
equivalences in all three models.
\end{summarytext}
\metadata{Primary 55P60, 03E35. Secondary 55P42, 03E45, 16E30.}
{Cohomological localization, stable homotopy, diamond, uniformization, class forcing.}
\frontcontents

\section{The existence problem}\label{intro}
For spectra $X$ and $E$, write $[X,E]$ for stable homotopy classes
of maps. Put
\[
  \Ac(E)=\{X:[\Sigma^j X,E]=0\text{ for every }j\in\Z\}.
\]
A localization of $J$ with respect to $E^*$ is a triangle
$C\to J\to J_{\mathrm{loc}}\to\Sigma C$ with $C\in\Ac(E)$ and
$[X,J_{\mathrm{loc}}]=0$ for every $X\in\Ac(E)$. These conditions
give the universal property of the map out of $J$. We take
existence to mean existence for each object. This formulation
quantifies only over sets once a model for spectra has been fixed.

Bousfield's localization theorem for homology \cite{Bo} applies to
the class of spectra killed by smashing with a fixed spectrum.
The corresponding existence question for cohomology is discussed in
\cite{Cas,CG}. For simplicial sets, arbitrarily large supercompact
cardinals suffice \cite[Theorem 9.5]{BCMR}. For both simplicial sets
and spectra, Casacuberta and Guti\'errez prove existence from the
weak Vop\v enka principle and even from a proper class of
$\Pi_3$-strong cardinals \cite[Corollary 4.1 and Theorem 4.2]{CG}.
Here we give a relative consistency result in each direction.

\begin{main}[Independence for spectra]\label{A}
Suppose $\ZFC$ is consistent. The following assertion is independent
of $\ZFC+\GCH$, hence of $\ZFC$.
\[
 \text{For every spectrum $E$, every spectrum admits an
 $E^*$-localization.}
\]
More precisely, the assertion holds in $V=\mathbf L$. There is a model of
$\ZFC+\GCH$ in which, for a countable spectrum $E$ with homotopy
concentrated in nonpositive even degrees, a spectrum $Y$ with each
$\pi_jY$ finite has no weak coreflection into $\Ac(E)$.
\end{main}

Here \emph{countable} means that the total graded homotopy group
is countable. A weak coreflection of $Y$ into a full subcategory
$\K$ is a map $C\to Y$ with $C\in\K$ through which every $X\to Y$
with $X\in\K$ factors. The fibre of a localization supplies such
a map by exactness. To refute existence we will rule out even this
factorization property directly.

Call a class \emph{homological} if it has the form
$\{X:X\sm W\simeq0\}$ for some spectrum $W$. Write $\Loc$ for
generation under triangles, shifts, retracts and coproducts.
Hovey's conjecture \cite{Hov,Cas} asks for homological
realization of cohomological classes. We distinguish that property
from existence of localization even for countable coefficients.

\begin{main}[One countable coefficient]\label{three}
Assume $\operatorname{Con}(\ZFC)$. Each row of the table below
occurs in a model of $\ZFC+\GCH$, for the prescription of $E$ in
Section~\ref{countable}. The last column gives the least infinite
bound on the sizes of generators of $\Ac(E)$ as a localizing subcategory.
\end{main}
\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccc@{}}
\toprule
Model & Homological & Localization exists & Least infinite bound\\
\midrule
Constructible universe & yes & yes & $\aleph_0$\\
First step at $\aleph_1$ & no & yes & $\aleph_1$\\
All successor steps & no & no & no set bound\\
\bottomrule
\end{tabular}
\end{center}
In the first two models all cohomological localizations exist
for both spectra and simplicial sets. In the first model every countable coefficient
has a homological class. In the second, the failure of this
statement has a witness among test spectra of size at most
$\aleph_1$. Thus the universal homological realization statement
for countable coefficients is itself independent. We use the
same construction within each universe and prove its properties
internally in that universe.

The negative construction also gives a countable hereditary algebra
$R$ and a countable left module $N$ such that $\ker\RHom_R(-,N)$
in the unbounded derived category has no weak coreflection at a
simple injective. This is proved first, in Section~\ref{real}.

For simplicial sets we prove existence for all theories under the
same prediction hypothesis as for spectra
(Proposition~\ref{smallpairs}). Our countable $E$ gives exactly
the mod-$2$ homology equivalences on spaces in every model
(Proposition~\ref{boundedabove}). The negative assertion in
Theorem~\ref{A} concerns spectra only. Even for spectra the sphere
itself is ruled out as a witness by Corollary~\ref{spherecase}.

\subsection{How the arguments fit together}
In the positive direction, present a spectrum by its restricted Yoneda
functor on finite spectra. The kernel of the map to morphisms of such
functors is an $\Ext^1$ group. A stationary prediction
principle gives a filtration with small factors on which the relevant
$\Ext^1$ groups vanish. The vanishing of the Hom groups is recovered
by passing to sufficiently many subobjects of the filtration.
We handle the shifts of $E$ separately to retain the countable bound.

For the other direction put $k=\F$ and $B=k^\omega/k^{(\omega)}$.
The key system takes a scalar assignment on a set of variables to
a family of sequences modulo finite error. If inverses of such
systems can calculate arbitrary linear operations, then for every
size bound a single map from an acyclic object to $Y$ forces any
acyclic approximation through which it factors to exceed the bound.
Section~\ref{obstruction} isolates this linear argument.
In Section~\ref{countable} two types of multiplication
on shifted Brown--Peterson modules realize an ordinary stable boundary
whose target contains exactly the required quotient $B$.

Sections~\ref{interp}--\ref{fusion} build one forcing step. We list
names for colourings to obtain solutions. To ensure uniqueness we add
a ladder that defeats a proposed nonzero homogeneous solution while
preserving the earlier solutions. Figure~\ref{fig:models} shows where
the two forcing arguments diverge. Section~\ref{outer} also gives a
set-forcing alternative from an inaccessible cardinal.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\hypersetup{linkcolor=black}
\vspace*{7pt}
\hrule height .35pt
\vspace{9pt}
\begin{tikzpicture}[x=1cm,y=1cm,
 every node/.style={align=center,inner sep=1.5pt,font=\small},
 flow/.style={-{Stealth[length=1.65mm,width=1.25mm]},line width=.45pt,
              shorten >=3pt,shorten <=3pt},
 result/.style={anchor=north,font=\small\itshape}]
\node (pred) at (0,0) {Stationary prediction\\[-1pt]{\footnotesize\S\ref{pred}}};
\node (step) at (5.55,0) {One forcing step\\[-1pt]{\footnotesize Proposition~\ref{step}}};
\node (obs) at (11.1,0) {Linear obstruction\\[-1pt]{\footnotesize Lemma~\ref{closure}}};
\node (gen) at (0,-1.7) {Small generators\\[-1pt]{\footnotesize Theorem~\ref{pos}}};
\node (first) at (3.7,-1.7) {First step at $\aleph_1$\\[-1pt]{\footnotesize\S\ref{models}}};
\node (all) at (7.4,-1.7) {Class iteration\\[-1pt]{\footnotesize Theorem~\ref{zfc}}};
\node (spec) at (11.1,-1.7) {Spectral realization\\[-1pt]{\footnotesize Theorem~\ref{countthm}}};
\node[result] (L) at (0,-3.04) {Homological\\in $\mathbf L$};
\node[result] (M) at (3.7,-3.04) {Localization without\\homological realization};
\node[result] (N) at (9.25,-3.04) {Failure of weak coreflection\\and hence of localization};
\draw[flow] (pred.south) -- (gen.north);
\draw[flow] (step.south) -- (first.north);
\draw[flow] (step.south) -- (all.north);
\draw[flow] (obs.south) -- (spec.north);
\draw[flow] (gen.south) -- (L.north);
\draw[flow] (gen.south) -- ([xshift=-9mm]M.north);
\draw[flow] (first.south) -- (M.north);
\draw[flow] (all.south) -- ([xshift=-4mm]N.north);
\draw[flow] (spec.south) -- ([xshift=4mm]N.north);
\end{tikzpicture}\par
\medskip
\refstepcounter{figure}\label{fig:models}
\footnotesize\textbf{Figure~\thefigure.} The three cases of Theorem~\ref{three}, in the order of the table.
The arrows indicate the main inputs. Sections~\ref{duals} and~\ref{models} establish the homological comparisons.\par
\vspace{7pt}
\hrule height .35pt
\end{minipage}
\end{center}

\section{Small generators under prediction}\label{pred}
The positive argument refines the constructibility proof in
\cite{CL}. Our use of separate coefficient functors for the shifts of
$E$ avoids raising the bound on their sizes to the power $\aleph_0$.
We first recall the reduction to flat functors.
Throughout the paper $\mathbf L$ denotes the constructible universe.
The letter $L$ without boldface will also denote a vector space.

Let $\Fin$ be a small skeleton of the category of finite spectra and homotopy classes of
maps. It is countable. Let $\G$ be the category of additive functors
$\Fin^{\mathrm{op}}\to\mathrm{Ab}$. The size $|M|$ of $M\in\G$ is $\aleph_0$ plus the
number of its elements. Put $h_X(F)=[F,X]$. This functor is homological, hence flat, that is, a directed
colimit of representable functors. A subfunctor $K\subseteq M$ of a flat functor is
\emph{pure} if $M/K$ is flat. Then $K$ is flat as well. Equivalently, any finite
system of equations with constants in $K$ solvable in $M$ is solvable in $K$. So every subset of $M$ of
size $\le\kappa$, $\kappa\ge\aleph_0$, is contained in a pure subfunctor of size
$\le\kappa$. Unions of chains of pure subfunctors are pure.

\begin{lem}\label{l:pd}
Every flat $M\in\G$ has projective dimension at most one. Consequently $\Ext^2_\G(M,N)=0$
for all $N$, and if $K\subseteq M$ is pure, then $\Ext^1(M,N)\to\Ext^1(K,N)$ is surjective.
\end{lem}
\begin{proof}
For a countable flat $M$, the category of elements of $M$ is
filtered and countable, since $\Fin$ has only countably many
morphisms. It has a cofinal sequence, obtained by enumerating the
objects and parallel pairs and successively taking cocones and
equalizing the pairs. Thus $M$ is a sequential colimit of
representables. The telescope gives a projective resolution of length
one. In general $M$ is the union of a continuous chain of pure subfunctors with countable flat
successive factors. By dimension shifting, it suffices to show
$\Ext^1(M,Q)=0$ for every cokernel $Q$ of an embedding into an
injective. This vanishing holds for each countable flat factor, hence
for $M$ by the Eklof lemma. Explicitly, in an extension by $Q$, a
partial splitting on a stage can be extended across its successor
by quotienting out its image and splitting the resulting extension
of the factor. At limits take unions.
For the last assertion use the long exact sequence for $M/K$.
\end{proof}

\begin{lem}[Adams]\label{l:adams}
Every flat functor is isomorphic to some $h_X$. There is a natural exact sequence
\begin{equation}\label{eq:ses}
 0\to\Ext^1_\G(h_{\Sigma X},h_Y)\to[X,Y]\to\Hom_\G(h_X,h_Y)\to0 .
\end{equation}
\end{lem}
\begin{proof}
This is \cite{Ad,Ne,CS}. We recall the argument. Projectives in $\G$ are retracts of sums of representable
functors, and these sums are the functors $h_W$ for wedges $W$ of finite spectra. A countably
infinite sum of copies of a free functor containing a given projective
as a summand absorbs that projective. Adding an identity on such a
sum to a length-one projective resolution, we obtain a free resolution $0\to h_{W_1}\to h_{W_0}\to M\to0$ of
a given flat $M$. It is induced by a map $W_1\to W_0$. All its suspensions also induce
monomorphisms, since suspension is an automorphism of $\Fin$. Hence $h_X\cong M$ for the cofibre $X$.
If $M=h_{X'}$, the map $W_0\to X'$ vanishes on $W_1$, and the induced map $X\to X'$ is an
equivalence. Now apply $[-,Y]$ to the cofibre sequence and use $[W,Y]=\Hom(h_W,h_Y)$.
\end{proof}

For a fixed $E$ put $N_n=h_{\Sigma^nE}$. Allowing all shifts in
\eqref{eq:ses} gives
\begin{equation}\label{eq:crit}
 X\in\Ac(E)\quad\Longleftrightarrow\quad
 \Hom_{\G}(h_X,N_n)=\Ext^1_{\G}(h_X,N_n)=0
 \quad(n\in\Z).
\end{equation}
By finite cell induction the size of $h_X$ is
$\|X\|=\aleph_0+|\pi_*X|$, and $|N_n|=\|E\|$. In particular
isomorphism types of spectra of bounded size form a set, since
a functor isomorphism lifts by Lemma~\ref{l:adams} and spheres
detect equivalences.

\subsection{Stationary prediction and a filtration}

For regular uncountable $\lambda$ and stationary $S\subseteq\lambda$,
write $\Phi_\lambda(S)$ for the following form of weak diamond.
For every colouring $c:\bigcup_{\alpha\in S}{}^\alpha 2\to2$ there
is a function $d:S\to2$ such that for every $z\in{}^\lambda 2$ the
set of $\alpha\in S$ with $c(z\res\alpha)=d(\alpha)$ is stationary.
We use this on each stationary set needed in the proof. A prediction
statement on $\lambda$ alone is insufficient for the argument.
Jensen's diamond in $\mathbf L$ gives the stated hypothesis
\cite{Jen,EM}.

Here $\diamondsuit_\lambda(S)$ means that there are guesses
$A_\alpha\subseteq\alpha$ for $\alpha\in S$ with
$\{\alpha\in S:A\cap\alpha=A_\alpha\}$ stationary for every
$A\subseteq\lambda$. Applying a colouring to the guesses gives
$\Phi_\lambda(S)$. The following use of weak diamond is a version
of the extension argument in \cite[Chapter XII]{EM}.

\begin{lem}[Two choices at a bad stage]\label{predict}
Let $M=\bigcup_{\alpha<\lambda}M_\alpha$ be a continuous union of
pure subobjects of size $<\lambda$, with $M$ flat, and let $|N|<\lambda$.
Suppose $\Ext^1(M,N)=0$. If
\[
 S=\{\alpha<\lambda:\Ext^1(M_{\alpha+1}/M_\alpha,N)\ne0\}
\]
is stationary, then $\Phi_\lambda(S)$ fails.
\end{lem}
\begin{proof}
Construct in advance a binary tree of extensions on the underlying
sorted sets $N\times M_\alpha$, with inclusions on each branch and
unions at limits. Each node at level $\alpha$ has an extension to the
next level by the surjectivity just noted. At $\alpha\in S$ take as a
second choice the Baer sum of the first with the pullback of a fixed
nonsplit extension of $M_{\alpha+1}/M_\alpha$ by $N$. Identify the
overlap using the canonical splitting of the pullback over $M_\alpha$.
At other levels duplicate the first choice.

A splitting at a node over $\alpha\in S$ cannot extend to both children.
Subtracting the two extensions of that splitting would split the
pullback by a section agreeing with its canonical section on
$M_\alpha$. Passing to the quotient would split the chosen nonsplit
extension.

Code a branch and a proposed splitting by one binary sequence of length
$\lambda$. On a club its initial segment recovers the node and the
restriction to $M_\alpha$. Indeed the sets of coding positions for the
branch, the elements of $M$ and the graph of a proposed section have size
at most $\lambda$. Their natural filtrations by levels are continuous
with stages of size $<\lambda$. After fixing an enumeration, closure
under its forward and inverse coding functions gives the club. For a
valid splitting colour the code by a child to which it cannot extend.
Use a default colour for invalid codes.

If a predictor exists, follow its choices on $S$ and zero elsewhere.
The union extension splits. Code this branch together with an actual
splitting. A correct prediction on the coding club makes continuation
of that splitting impossible.
\end{proof}

\begin{prop}[Simultaneous filtration]\label{fil}
Let $\rho\ge\aleph_0$, and let $\{N_m:m\in D_0\}$ be a family
of at most $\rho$ functors each of size at most $\rho$.
Assume $\Phi_\lambda(S)$ for stationary subsets of every regular
$\lambda>\rho$. The flat functors $M$ satisfying
\begin{equation}\label{extzero}
                \Ext^1(M,N_m)=0\quad (m\in D_0)
\end{equation}
are filtered by those of size at most $\rho$ satisfying the same conditions.
\end{prop}
\begin{proof}
Let $\Ss$ be representatives for the small factors in the assertion,
including zero. Induct on $\lambda=|M|$. Only $\lambda>\rho$ needs
consideration. Each pure subobject of $M$ satisfies \eqref{extzero}.

\step{Regular $\lambda$}
Choose a continuous pure chain from zero, with stages of size
$<\lambda$ and union $M$. Thin it continuously so that if any later
quotient over the current stage violates \eqref{extzero}, the next
quotient does. To see this, choose a witnessing later stage as the
next one, taking suprema at limits. A violation persists at all larger
stages by surjectivity of restriction for pure subobjects.
For each fixed $m$ the bad successor indices form a nonstationary
set by Lemma~\ref{predict}. Their union is nonstationary since
$|D_0|<\lambda$. Restrict to a club avoiding the union, with zero
adjoined. All successive factors of this subchain satisfy
\eqref{extzero} and are flat. Insert the filtrations given by induction.

\step{Singular $\lambda$}
For each regular $\kappa$ with $\rho<\kappa<\lambda$, the pure subobjects of $M$
of size $<\kappa$ cover every subset of that size and are closed
under unions of chains of length $<\kappa$. They are $\Ss$-filtered by
induction. Apply Shelah's singular compactness theorem in the form of
\cite[Definition 1.1, Theorem 1.4 and Section 2, Example III]{Ek}.
To check its module hypotheses, use the direct-sum matrix ring of
$\Fin$ with a unit adjoined. Its size is countable. The functors
identify with modules in which every element has a finite local unit.
This property passes to submodules, quotients and extensions. For
extensions first take a local unit for the image, then enlarge it to
cover the error in the kernel. A module of size $\le\rho$ over this
ring is $\le\rho$-presented. Hence the theorem gives the desired
filtration in the functor category.
\end{proof}

\begin{thm}[Generation and existence]\label{pos}
Let $\rho\ge\|E\|$ and suppose $\Phi_\lambda(S)$ holds for every
stationary $S$ in every regular $\lambda>\rho$. Then $\Ac(E)$
is generated by its members of size at most $\rho$, and all
$E^*$-localizations exist.
\end{thm}
\begin{proof}
Use $N_n=h_{\Sigma^n E}$ separately for $n\in\Z$ in
Proposition~\ref{fil}, using $|N_n|\le \rho$. For $X\in\Ac(E)$
let $M=h_X$. The generalized Hill lemma
\cite[Theorem 2.1]{St} gives a family of subfunctors $H$ closed under
sums, covering each subset of size $\le\rho$ by a member of that
size, with $M/H$ filtered by the same factors. Here the regular
cardinal used for the lemma is $\rho^+$. By flatness of the
factors and the Eklof lemma, $M/H$ is flat and satisfies
\eqref{extzero}. In particular $H$ is pure. For every $n$ the outer
terms of
\[
 \Hom(M,N_n)\longrightarrow\Hom(H,N_n)\longrightarrow\Ext^1(M/H,N_n)
\]
vanish. Restriction also gives $\Ext^1(H,N_n)=0$. Thus every such
$H$ is the restricted Yoneda functor of an acyclic spectrum.

Let $\LL$ be generated by the acyclics of size at most $\rho$.
The localization theorem for
well-generated triangulated categories \cite{Nee} gives localization
away from this set, since spectra are compactly generated. The fibre
is in $\LL$ and the local object is in $\LL^\perp$. The localization of
an acyclic $X$ is still acyclic, since the fibre lies in $\LL$.
If this local acyclic $Y$ were nonzero, a nonzero element of $h_Y$
would lie in a small $H$ as above. The inclusion lifts by
Lemma~\ref{l:adams} to a nonzero map to $Y$ from a generator of $\LL$,
a contradiction.
It follows that $\LL=\Ac(E)$ and that this localization has the
required universal property.
\end{proof}
\begin{cor}\label{poscor}
In $\mathbf L$ all cohomological localizations of spectra exist.
In any universe in which one fails, there are unboundedly many
regular cardinals $\lambda$ carrying a stationary set $S$ with
$\neg\Phi_\lambda(S)$.
\end{cor}
\begin{proof}
In $\mathbf L$ take $\rho=\|E\|$. If the failures of weak diamond
are bounded, take $\rho$ also above that bound and apply
Theorem~\ref{pos} to each $E$.
\end{proof}

\subsection{The positive result for spaces}
We give the passage to spaces because the negative argument will
use unbounded spectra. For a simplicial set $X$ use its suspension
spectrum after adjoining a disjoint basepoint. An $E^*$-equivalence
is a map inducing isomorphisms in all degrees. An inclusion
$X\subseteq Y$ is such a map exactly when the spectrum
$\Sigma^\infty(Y_+/X_+)$ lies in $\Ac(E)$.

\begin{prop}[Small pairs]\label{smallpairs}
Under the hypotheses of Theorem~\ref{pos}, $E^*$-localization
of simplicial sets is localization at a set of inclusions between
simplicial sets with at most $\rho$ simplices. In particular it
exists in $\mathbf L$ for every $E$.
\end{prop}
\begin{proof}
Fix an $E^*$-equivalence $X\subseteq Y$. For a simplicial subset
$K\subseteq Y$ put
\[
          g(K)=h_{\Sigma^\infty(K_+/(K\cap X)_+)},\qquad M=g(Y).
\]
The functor $g$ preserves directed unions as filtered colimits, by
compactness of finite spectra. If $K$ has at most $\rho$ simplices,
then $|g(K)|\le\rho$ by the cellular filtration.

Given a simplex $y$ in $Y$, choose $K_0$ generated by $y$. Take
the family of subfunctors of $M$ given by the Hill lemma in the
proof of Theorem~\ref{pos}. Recursively choose increasing $K_i$
and increasing members $H_i$ of this family, all of size at most
$\rho$, with
\[
 \operatorname{im}(g(K_i)\to M)\subseteq H_i
       \subseteq\operatorname{im}(g(K_{i+1})\to M)
\]
and with $\ker(g(K_i)\to M)$ killed in $g(K_{i+1})$.
For the first inclusion use the covering property, including
$H_{i-1}$ when present. For the other requirements choose a small
witness for each element to be lifted or killed, using the filtered
colimit description, and take their union with $K_i$. At the
union $K=\bigcup_{i<\omega} K_i$, the functor $g(K)$ embeds in
$M$ with image $\bigcup_i H_i$. This sum belongs to the family.
By \eqref{eq:crit}, $K\cap X\subseteq K$ is an $E^*$-equivalence.

Let $J$ represent the set of small inclusions so obtained, allowing
all $E^*$-equivalences of this size. Starting at $X$, adjoin a
missing simplex of $Y$ at each step by pushing out a member of $J$
as above. At a limit take the union. An intermediate inclusion
from $X$ is still an $E^*$-equivalence, since its suspension
cofibre is built from acyclics by extensions and filtered homotopy
colimits. A localizing subcategory of spectra is closed under the
latter, as one sees from the simplicial replacement and its
skeletal filtration. Thus the inclusion into $Y$ remains an
$E^*$-equivalence, so the construction continues until it reaches $Y$.

Localization at $J$ exists \cite[Theorem 4.1.1]{Hir}.
Every $J$-local Kan complex takes the inclusions in $J$ to trivial
fibrations of mapping spaces. This persists through pushouts and
transfinite composition, by the lifting property. Thus every
$E^*$-equivalence is a $J$-equivalence, using the mapping cylinder
to reduce to inclusions. Conversely the fibrant spaces
$\Omega^\infty\Sigma^j E$, for all $j\in\Z$, are $J$-local by
adjunction and the definition of $J$. Their mapping spaces are
grouplike, so testing homotopy groups at the basepoint and testing
components suffices. They detect $E^*$-equivalences, proving the
converse.
\end{proof}

\section{Homological realization for countable coefficients}\label{duals}
For a spectrum $E$ let $D E$ be its character dual, defined by
\[
 [X,D E]=\Hom_{\Z}\big(\pi_0(X\sm E),\mathbb R/\Z\big).
\]
Brown representability applies because the circle group is injective
and takes direct sums to products under $\Hom_{\Z}(-,\mathbb R/\Z)$.
Write $\mathcal H_E=\{X:X\sm D E\simeq0\}$. The topology on a character
group below is pointwise convergence, with compact circle as target.
The characters are algebraic homomorphisms from discrete groups.

\begin{lem}[Detection on a finite source]\label{finiteChar}
If $Y\in\mathcal H_E$, $F$ is finite and $a:F\to Y$, then for each
integer $m$ the map $a$ factors as $F\xrightarrow{u}G\to Y$ with $G$
finite and
\[
 u^*:[G,\Sigma^m E]\longrightarrow[F,\Sigma^m E]
 \quad\text{zero}.
\]
\end{lem}
\begin{proof}
Put $A=[F,\Sigma^m E]$. Finite duality identifies
$\pi_m(F\sm D E)$ naturally with the character group $A^\vee$.
Indeed both are $\Hom_{\Z}(\pi_{-m}(F^\vee\sm E),\mathbb R/\Z)$
with $F^\vee$ the finite dual. Write $Y$ as a filtered homotopy
colimit of finite spectra and represent $a$ at a stage. Every element
of $\pi_m(F\sm D E)$ dies at some later stage by the hypothesis.
Thus the annihilators of $\operatorname{im}u^*$ for these later
factorizations cover $A^\vee$. The family is directed upwards.
There are only countably many possible maps $u$ up to isomorphism
of their finite targets, even when the diagram itself is uncountable.

These annihilators are closed subgroups of a compact Hausdorff group.
By Baire one has nonempty interior and therefore finite index. A
common upper bound for this subgroup and subgroups containing each
of finitely many coset representatives is all of $A^\vee$. Characters
separate points, so the corresponding image is zero.
\end{proof}

\begin{prop}[The countable comparison]\label{compare}
In $\ZFC$ one has $\mathcal H_E\subseteq\Ac(E)$ for every $E$.
If $E$ is countable and $\Ac(E)$ is generated by its countable
members, then $\mathcal H_E=\Ac(E)$.
\end{prop}
\begin{proof}
Let $\LL$ be generated by the countable objects in
$\mathcal H_E\cap\Ac(E)$. Suppose $Y\in\mathcal H_E$ is right
orthogonal to $\LL$ and there is a nonzero map $F_0\to Y$ from
a sphere. By Lemma~\ref{finiteChar} we may factor it successively
through a sequence of finite spectra $F_i\to F_{i+1}\to Y$,
requiring $[F_{i+1},\Sigma^m E]\to[F_i,\Sigma^m E]$ to vanish
for $|m|\le i$. A finite number of successive factorizations
achieves all these requirements at once.
The telescope $T$ of the sequence is countable. The Milnor
sequences for maps out of $T$ have zero inverse limit and zero
first derived limit for each shift of $E$, since the transitions
are eventually zero. Thus $T\in\Ac(E)$. By finite duality the
direct systems computing $\pi_m(T\sm D E)$ also have eventually
zero transitions. Hence $T\in\LL$. The compatible maps $F_i\to Y$
extend to a map $T\to Y$ by the telescope triangle. Its restriction
to $F_0$ is nonzero, a contradiction.

For any $X\in\mathcal H_E$, localize away from the set of generators
of $\LL$. The fibre lies in $\LL$ and the local object still belongs
to $\mathcal H_E$. The preceding paragraph makes it zero, proving
$\mathcal H_E=\LL\subseteq\Ac(E)$.

For the other inclusion suppose $E$ and $X$ are countable and $X\in\Ac(E)$.
A spectrum with countable total homotopy admits a countable cellular
model, obtained by surjecting on homotopy by a countable wedge of
spheres and successively killing the countable kernels. Compactness
of sphere sources permits each attaching map to be chosen through
a finite subcomplex. Exhaust this model by finite spectra $X_i$.
Fix $m$. The groups $G_i=[X_i,\Sigma^m E]$ are countable.
The Milnor sequences in adjacent degrees give
$\lim G_i=\lim^1G_i=0$. We include the stabilization argument.
If the images in some $G_i$ keep dropping, choose indices $n_j$
strictly increasing and $a_j\in G_{n_j}$ whose images in $G_i$
lie outside the image from $G_{n_{j+1}}$. For each binary sequence
$\epsilon$ solve the difference equations
$x_n-f_{n,n+1}x_{n+1}=b_n$ with $b_{n_j}=\epsilon_j a_j$ and
$b_n=0$ elsewhere, where $f_{n,n+1}$ are the transitions.
This is possible since $\lim^1 G_i=0$. Distinct sequences give
distinct $x_i$ by reducing at the first difference $j$ modulo the
image from $G_{n_{j+1}}$, contrary to countability. The stabilized
images map onto one another and hence vanish by $\lim G_i=0$.
Dualizing, $\pi_m(X\sm D E)=0$. This holds for every $m$, so all
countable generators in the assertion belong to $\mathcal H_E$.
\end{proof}

In particular the bound from Section~\ref{pred} for $\rho=\aleph_0$
proves homological realization for every countable coefficient in
the constructible universe. The distinction between the sizes of
the source and of the coefficient will matter in the middle model.

\section{Calculating linear operations from inverses}\label{lin}
From now on $k=\F$ and $B=k^\omega/k^{(\omega)}$. The dual
of a vector space is the full algebraic dual. Write $k^{(I)}$ for the free vector space on $I$ and $k^I$ for
its algebraic dual. We use systems of the form
\begin{equation}\label{matrix}
 D:k^V\longrightarrow B^S,\qquad
      (Dx)_s=[(x(r_n e_s))_{n<\omega}],
 \qquad r_n:k^{(S)}\longrightarrow k^{(V)} .
\end{equation}
Here $e_s$ is the basis vector indexed by $s$. Each coordinate
at a fixed $n$ uses a finite linear combination of scalar variables.
A row in $B$ imposes equality modulo finite error. Invertibility
always means bijectivity for arbitrary right-hand sides.

\begin{defn}[Calculation]\label{calc}
A linear map $F:k^I\to k^J$ is \emph{calculable} if there are
auxiliary scalar variables $t\in k^D$ and equations
\begin{equation}\label{comp}
                A t+R z=b,\qquad z\in k^I,\quad b\in B^S,
\end{equation}
with $A,R$ of the form \eqref{matrix}, $A$ bijective, such that
for $b=0$ specified coordinates of the solution $t$ give $F(z)$.
We also allow a coordinate of the input or zero as an output.
We say the calculation has size at most $\lambda$ if all index
sets have size at most $\lambda$. Write \textup{(U)} for the
assertion that every linear map $k^I\to k^J$ on set-indexed
products is calculable.
\end{defn}

It is important that a calculation includes an inverse on the entire
space of right-hand sides. We record two elementary rules.
\begin{enumerate}
\item One can use arbitrarily many calculations in parallel, with
fresh auxiliary variables. One can also use their outputs as inputs
of later calculations, along a well-founded relation. For fixed
inputs and arbitrary auxiliary right-hand sides, recursion gives
unique values. Each output is its intended value plus a constant
depending only on the auxiliary right-hand sides. When a calculation
is substituted into another system this just translates that system's
right-hand side. Every scalar slot in a row still uses only finitely
many variables.
\item Once an invertible system \eqref{matrix} with $|V|=|S|=\aleph_1$
is available, exact scalar equations with finitely many variables per
row may be used as well. Pad a block of scalar rows with independent
identity equations on fresh variables to a multiple of $\aleph_1$.
Apply the given invertible map to blocks of $\aleph_1$ scalar
left-hand sides. The resulting rows have the form \eqref{matrix},
since each slot in the map uses only finitely many old rows.
Invertibility preserves all solution claims, including for arbitrary
right-hand sides after translating them back. In particular one
can now name a finite sum by an auxiliary variable.
\end{enumerate}
In using these rules, a tree with branching at most an infinite
$\lambda$ contains at most $\lambda$ nodes when it has a single
root and each node is reached by a finite path. There is no
uniform finite bound on the depths required.

\section{An obstruction to small approximations}\label{obstruction}
Fix the following two hypotheses for the obstruction argument.
We assume (U) and the existence of an invertible block
$k^{\omega_1}\to B^{\omega_1}$ of the form \eqref{matrix}.
The construction of a model satisfying them begins in
Section~\ref{interp}.

Split a binary sequence into three subsequences by the residue of
its index modulo three, in the order $1,0,2$. This gives a fixed isomorphism
\[
                        \theta:B\longrightarrow W'=B^3.
\]
For vector spaces $L,H$ with maps $r_n:L\to H$ let
\begin{equation}\label{tau}
 \tau_r:H^*\longrightarrow\Hom_k(L,W'),\qquad
 x\longmapsto(\ell\mapsto\theta([(x r_n(\ell))_n])).
\end{equation}
With chosen bases this allows three independent rows of
\eqref{matrix} for each basis element of $L$, by interleaving
the three representing sequences. The fixed $\theta$ has no
dependence on the cardinality of the example.

\begin{lem}[Closure obstruction]\label{closure}
Given any cardinal $\lambda\ge\aleph_1$ there are data $r$ with
$\tau_r$ bijective and a single $x_*\in H^*$ such that any linear subspace $D\subseteq H^*$ with the
following properties has cardinality at least $2^\lambda$.
\begin{enumerate}
\item $D$ contains $x_*$ and is closed under pointwise application
of any linear functional $k^J\to k$ to any $J$-indexed family in $D$.
\item $\tau_r(D)$ is closed under postcomposition by the endomorphisms
$(a,b,c)\mapsto(a,0,0)$, $(a,b,c)\mapsto(b,0,0)$ and
$(a,b,c)\mapsto(\mathbf 1_J a,0,0)$ of $W'$ for $J\subseteq\omega$.
Here $\mathbf 1_J$ keeps only the coordinates in $J$ modulo finite
support.
\end{enumerate}
Moreover $\tau_r(x_*)$ is zero on all but one basis vector
of $L$, where it takes the value $([1],0,0)$ with $[1]$ the
class of the constant sequence.
\end{lem}
\begin{proof}
\step{The desired outputs}
Let $I=\lambda\times\omega$ in blocks $\{\alpha\}\times\omega$.
Use $e_{\alpha m}$ for coordinate vectors in the product $k^I$.
Fix a bijective system $P_0:k^I\to B^I$ of type \eqref{matrix}
by using the $\aleph_1$ block on disjoint pieces. Choose scalar
representatives $p_{j,i,n}$ so that
\[
        (P_0 e_i)_j=[(p_{j,i,n})_{n<\omega}]\qquad(i,j\in I).
\]
For each $i\in I$ and $n<\omega$ let $w_{i,n}\in k^{I\times\omega}$
have only column $n$ possibly nonzero, with value $p_{j,i,n}$
at $(j,n)$. Denote by $Q$ the map taking the class modulo finite
support on each countable row. Thus $Q w_{i,n}=0$ for every $n$.
But putting all these individual columns together gives a matrix
whose image under $Q$ is $P_0 e_i$.

Fix a bijection $\pi:\omega\times\omega\to\omega$.
For $0<\alpha<\lambda$ choose countably many vectors
$v_{\alpha mn}$ supported on earlier blocks. For $\alpha=\gamma+1$
take the characteristic functions of disjoint infinite subsets of
block $\gamma$. For limit $\alpha$ take the characteristic functions
of $\{(\gamma,\pi(m,n)):\gamma<\alpha\}$ for $m,n<\omega$.
All the $v_{\alpha mn}$ are independent modulo $k^{(I)}$.
In a finite combination take the largest $\alpha$ present.
At a successor the last block witnesses infinite support. At a limit
use the disjoint columns above the finitely many earlier bounds.

To start the construction from one element take a disjoint
set $J_0$ of size $\aleph_1$ with a bijective system
$P_*:k^{J_0}\to B^{J_0}$ as above. Fix a row $j_*\in J_0$ and let
$z_*$ be the preimage of $[1]$ at that row and zero elsewhere.
For pairwise disjoint infinite subsets $J_{mn}\subseteq\omega$,
let $v_{0mn}$ be the preimages of $[\mathbf 1_{J_{mn}}]$
at that same row and zero elsewhere. These vectors are
independent by disjointness. Extend all vectors by zero on the
other part of $I\sqcup J_0$.

Choose a linear map $F:k^{I\sqcup J_0}\to k^{I\times\omega}$ with
\begin{equation}\label{growth}
        F(e_i)=0\ (i\in I),\qquad
        F(v_{\alpha mn})=w_{(\alpha,m),n}\quad(\alpha<\lambda).
\end{equation}
Linear extension is possible by the independence just proved.
The specified outputs need not be independent. The condition
$F(e_i)=0$ illustrates the distinction between an operation on a
product and one on the direct sum. The induction below only needs
the prescribed values on the $v_{\alpha mn}$.

\step{One system with three components}
Use (U) to calculate $F$ with equations $At+Rz=b$ as in
\eqref{comp}. Enlarge the index set to $I'\supseteq I\sqcup J_0$ and take
$P:k^{I'}\to B^{I'}$ to be $P_0$, $P_*$ and independent copies
of the $\aleph_1$ block on the remaining complement. Pad the auxiliary
equations by independent blocks of that same type, and reindex
them by $I'$. For example take $|I'\setminus (I\sqcup J_0)|$ infinite at
least the sizes of $I$ and the auxiliary equation set, and add
that many blocks. Extend $F$ using zero on the extra outputs
and ignoring the extra inputs. We use $A,R,Q$ for the resulting
padded data as well.

Use $L=k^{(I')}$ and use for $H$ a basis indexing the variables
$(z,y,t)$, with $z,y\in k^{I'}$. If $O(z,t)$ denotes the named
outputs of the calculation, define \eqref{tau} by
\begin{equation}\label{triangular}
      \tau_r(z,y,t)=(Pz,\ Py+Q O(z,t),\ At+Rz)
             \ \in B^{I'}\times B^{I'}\times B^{I'} .
\end{equation}
This has the required row form. In particular every scalar entry
of $O$ is a single coordinate or zero. The map is bijective by
solving first for $z$, then $t$, then $y$. Write
$u(z)=\tau_r^{-1}(Pz,0,0)$. Its named outputs are $Fz$ and
its second component is $y=P^{-1}QFz$ in characteristic two.

\step{Forcing growth by closure}
Use $x_*=u(z_*)$, so its image is as asserted. Put
\[
                   S=\{z:u(z)\in D\}.
\]
By (2), any first scalar-variable block $z$ of any element of $D$
belongs to $S$, using the projection $(a,b,c)\mapsto(a,0,0)$
on $W'$. If $e_i\in S$ for every $i$ in a subset $J\subseteq I$,
then every $v$ supported on $J$ is in $S$. Indeed apply (1) to
the $u(e_i)$ with a functional $k^J\to k$ sending each coordinate
vector to $v_i$. These prescriptions on a basis of the direct
sum extend linearly to the product. The resulting element has
first block $v$, which suffices by the projection.

Induct on $\alpha<\lambda$ to put every $e_{\alpha m}$ into $S$.
Fix $\alpha<\lambda$, $m<\omega$ and let $i=(\alpha,m)$.
If $\alpha=0$, apply the projections associated to $J_{mn}$ to
$\tau_r(x_*)$ to put all $v_{0mn}$ in $S$. At positive levels
the preceding paragraph puts every $v_{\alpha mn}$ in $S$
by the induction hypothesis. For $n<\omega$ the element $u(v_{\alpha mn})\in D$ has
named outputs $w_{i,n}$ and second block zero, since
$Qw_{i,n}=0$. Apply (1) to this countable family using a functional
$\sigma:k^\omega\to k$ sending each coordinate vector to $1$.
Such a functional is obtained by extending the sum from the direct
sum. The resulting element of $D$ has second block $y=0$. Its
named outputs put together exactly the columns $w_{i,n}$, because
each named output is a single coordinate or zero. Therefore its
second component \emph{after} applying $\tau_r$ is $P e_i$.
Use the endomorphism $(a,b,c)\mapsto(b,0,0)$ in (2) to get
$u(e_i)\in D$. This completes the induction.

Thus $S$ contains the entire product on $I$ extended by zero to
$I'$. Since $u$ is injective, $|D|\ge 2^\lambda$.
\end{proof}

\begin{rem}
No infinite operation was moved through $Q$. On the separate
matrices $w_{i,n}$ this quotient is zero, while on the matrix
formed from all their columns it need not be zero. The operation
$\sigma$ is applied to the individual scalar variables before
passing to the quotient. The countable family of projections at the first step can
be fixed once for all cardinalities.
\end{rem}
\section{An obstruction in a hereditary derived category}\label{real}
The linear obstruction first applies to a countable algebra. This section identifies the functorial property
we will need to reproduce in spectra.

\begin{thm}[The two realizations]\label{criterion}
Suppose \textup{(U)} holds and there is a bijection of the form
\eqref{matrix} from $k^{\omega_1}$ onto $B^{\omega_1}$.
\begin{enumerate}
\item Let $R$ be the path algebra over $k$ of the quiver with two
vertices and arrows $a_n:0\to1$ for $n<\omega$. For the countable
representation $N=(k^{(\omega)},k,(\operatorname{pr}_n)_n)$ the
inclusion of $\ker\RHom_R(-,N)$ in $\mathsf D(R)$ has no weak
coreflection at the simple injective $(k,0)$.
\item In spectra, the countable coefficient $E$ and the degreewise
finite target $Y$ constructed in Section~\ref{countable} give the
failure in Theorem~\ref{A}.
\end{enumerate}
\end{thm}
The coefficient in either assertion is fixed before a proposed
coreflection is considered. Only the source used to test that
coreflection depends on its size.

We use representations of the indicated quiver as left modules
over its path algebra, with $a_n=e_1 a_n e_0$. Reverse the ring
for the other convention. Let
\[
 q:k^\omega\longrightarrow B,\quad K_0=\ker(\theta q),
 \qquad
 N=(K_0,k,(\operatorname{pr}_n|K_0)_n).
\]
Here $q$ is the quotient. Since $\theta$ is an isomorphism,
$K_0=k^{(\omega)}$. Thus $N$ is countable and has the explicit
coordinate projections as its arrows. For a representation $M=(L,H,(r_n)_n)$
one has
\begin{equation}\label{derived}
         \RHom_R(M,N)=0\quad\Longleftrightarrow\quad
                    \tau_r\text{ is bijective}.
\end{equation}
Indeed, with $P_i$ the vertex projectives the resolution
\[
 0\longrightarrow\bigoplus_n P_1\otimes L
    \longrightarrow (P_0\otimes L)\oplus(P_1\otimes H)
    \longrightarrow M\longrightarrow 0
\]
is exact, since at vertex one the final map is
$((\ell_n),h)\mapsto \sum_n r_n(\ell_n)+h$. Its kernel is the
graph of the negative of that sum. Tensor products here are over $k$.
The Hom differential is
\[
       \Hom_k(L,K_0)\oplus H^*\longrightarrow\Hom_k(L,k^\omega),
                \quad (z,x)\longmapsto z+(x r_n)_n .
\]
Quotient by the first summand. Since $\theta q$ is onto, every
linear map from $L$ into $W'$ lifts, yielding \eqref{derived}.

The resolution also shows that $R$ is hereditary. Every complex
is isomorphic in $\mathsf D(R)$ to the direct sum of its shifted
cohomology modules. For each cohomology module lift the degree-zero
term of a length-one projective resolution to cycles in the
corresponding degree, then lift the relation term across the
surjection onto boundaries. The sum of the resulting chain maps is
a quasi-isomorphism. Consequently if a complex belongs to
$\K=\ker\RHom_R(-,N)$, its zeroth cohomology belongs to $\K$.

\begin{proof}[First step in the proof of Theorem~\ref{criterion}\textup{(1)}]
Let $J$ be the injective representing the functor
$M\mapsto\Hom_k(H,k)$, the right adjoint of evaluation at
vertex one applied to $k$. Explicitly its vertices are
$k^\omega$ and $k$ with the projections.
If $C\to J$ is a weak coreflection, write $C_0=H^0(C)$ and
$C_0=(L',H',(r'_n)_n)$. This module belongs to $\K$.

Choose $\lambda\ge\aleph_1$ with $2^\lambda>|(H')^*|$. Use Lemma~\ref{closure}
and the associated $M$. The functional $x_*$ gives a map $M\to J$.
A factorization through $C$ gives, on zeroth cohomology, a map
$(a,b):M\to C_0$ retaining this functional on $H$. Thus
$D=\{x'b:x'\in(H')^*\}$ contains $x_*$ and has the first
closure property, by taking pointwise combinations on $H'$.
Naturality of \eqref{tau} and its bijectivity for $C_0$ give
\[
        \tau_r(D)=\{y'a:y'\in\Hom_k(L',W')\}.
\]
This is closed under all endomorphisms of $W'$. The lower bound
of Lemma~\ref{closure} contradicts the choice of $\lambda$.
\end{proof}

\begin{cor}[A simple injective as the test object]\label{simple}
Under the hypotheses of Theorem~\ref{criterion} the module kernel has no
weak coreflection at $S_0=(k,0)$.
\end{cor}
\begin{proof}
Put $s\in k^\omega$ equal to the characteristic function of
$\{3j+1:j<\omega\}$. In the preceding proof take
$J'=(k^{(\omega)}+ks,k,(\operatorname{pr}_n)_n)\subset J$.
There is a short exact sequence
\[
                        0\to N\to J'\to S_0\to0 .
\]
For every member of $\K$ the map $J'\to S_0$ induces an
isomorphism on maps from that member. Thus a weak coreflection
at $S_0$ would lift to one at $J'$. But the particular module
map $M\to J$ used in the proof factors through $J'$. At vertex
zero it sends $\ell$ to $(x_* r_n(\ell))_n$, which modulo finite
support is a scalar multiple of $[s]$ by the last assertion of
Lemma~\ref{closure}. Factoring $M\to J'$ through a proposed weak
coreflection and composing into $J$ gives exactly the same
contradiction as before. More precisely, the proof chooses
$\lambda$ after the proposed source of the weak coreflection is
given, and works for that source at either object.
\end{proof}

\section{A countable coefficient in spectra}\label{countable}
We realize the same linear test by a boundary in a triangle
of spectra. The coefficient is built in Brown--Peterson modules.
All orthogonality and approximation statements are in ordinary
spectra. The distinction requires the calculation with the right
unit in Lemma~\ref{ordinary}.

\begin{thm}\label{countthm}
There exist spectra $Z,E,Y$ in a triangle
\begin{equation}\label{targettriangle}
                Z\longrightarrow E\longrightarrow Y
                      \xrightarrow{\partial}\Sigma Z
\end{equation}
in $\ZFC$, with $\pi_*E$ a countable graded $k$-vector space and
$\pi_jY$ finite for every $j$, with the following property.
Under the hypotheses of Theorem~\ref{criterion}, $\Ac(E)$ has no
weak coreflection at $Y$.
In particular the spectrum in Theorem~\ref{A} can be taken
countable. In contrast, the same construction in $\mathbf L$ yields a
coefficient whose acyclics are generated by countable spectra.
\end{thm}

\subsection{The two systems to be realized}
Consider a sequence of vector spaces $V_n$ for $n\ge0$, with
two maps $a_n,b_n:V_n\to V_{n-1}$ for $n\ge1$. In the three diagrams below all
displayed spans are direct sums.
\[
\begin{array}{c|c|c|c}
 &V_n&a_n&b_n\\ \hline
 \mathcal Z&\bigoplus_{s>n} k e_s & e_s\mapsto e_s &0\\
 \mathcal Y&k e_*&0&e_*\mapsto e_*\\
 \mathcal E&\mathcal Z_n\oplus k e_*&
          e_s\mapsto e_s,\ e_*\mapsto e_n&
          e_s\mapsto0,\ e_*\mapsto e_*
\end{array}
\]
They form a short exact sequence with subobject $\mathcal Z$ and
quotient $\mathcal Y$. The order of the two systems matters.
The $b$-maps on $\mathcal Y$ retain one scalar. The $a$-maps on
$\mathcal Z$ have zero inverse limit and give $B$ as their first
derived limit. The entry $a_n(e_*)=e_n$ couples exactly these two
groups.

\subsection{Graded blocks}
Use $P=\BP$ at $2$, with
$P_*=\Z_{(2)}[v_1,v_2,\ldots]$, $|v_i|=2(2^i-1)$.
We use its $\mathbb E_4$ structure and the monoidal category
of derived $P$-modules \cite{BM,Man}. Tensors in the construction
of the coefficient modules are derived tensors over $P$. They
are exact in each variable and preserve coproducts. Scalars from
$P_*$ can act on either tensor factor. Only even shifts occur
in the following block construction.

Choose successive disjoint triples of indices $i,i+1,i+2$,
one for each $n\ge1$, with $i=i_n$ strictly above all earlier
triples. Put $d_0=0$ and choose $i_n$ so large that
\begin{equation}\label{sparse}
                       |v_i|> d_{n-1}+n.
\end{equation}
Set $u=v_i$, $v=v_{i+1}$, $w=v_{i+2}$, $z=2^i$, and take
$t$ a power of two at least all earlier nilpotence exponents.
For definiteness use the least admissible $i_n$ satisfying
\eqref{sparse} and the least such $t$, starting with $t=1$.
Set $b=6zt$, $c=(3z-1)t$ and
\[
           x_n=u^t w^c,\qquad y_n=v^b,\qquad
           D_n=|x_n|=|y_n|,\qquad d_n=d_{n-1}+D_n .
\]
The degree identity is
$(z-1)+(3z-1)(4z-1)=6z(2z-1)$. The common degree is essential. The two maps will land in
distinct summands of the same top degree. Use the graded algebra
\begin{equation}\label{blockring}
            R_n=k[u,v,w]/(u^{t+1},v^{b+1},w^{c+1},uv,vw).
\end{equation}
It has basis the rectangle of monomials $u^j w^\ell$ for
$0\le j\le t$, $0\le\ell\le c$, and the positive powers
$v,\ldots,v^b$. Its two top monomials in degree $D_n$ are
$x_n,y_n$. The remaining monomials have degrees at most
$D_n-|v_i|$. The least positive degree is $|v_i|$.

Write $R_{\le n}=\bigotimes_{j=1}^n R_j$, with $R_{\le0}=k$,
and $R_\infty=\bigcup_n R_{\le n}$. Regard these as $P_*$-modules
by killing $2$ and every variable outside the indicated blocks.
The unions here are graded algebra unions, with the indicated
$P_*$-action on each algebra separately. Put $\mathfrak a=\ker(P_*\to R_\infty)$.

\begin{lem}[Realizing the two socle maps]\label{blocks}
There are $P$-modules $C_n$ with
$\pi_* C_n=\Sigma^{-d_n}R_{\le n}$ and maps
\[
                i_n^x,i_n^y:C_{n-1}\longrightarrow C_n
\]
inducing multiplication by the indicated top monomials. The map
from the sum of the two copies is injective on homotopy groups.
\end{lem}
\begin{proof}
For a positive-degree generator $v_j$ let $P/v_j^m$ denote
the module cofibre of multiplication by $v_j^m$. Products of
quotients by powers of distinct variables have the expected
homotopy groups, by successive cofibre sequences and regularity.
There are quotient maps $P/v_j^m\to P/v_j$ and top maps
\[
           \Sigma^{(m-1)|v_j|}P/v_j\longrightarrow P/v_j^m
\]
inducing multiplication by $v_j^{m-1}$. These come from squares
of the multiplication maps. For $m>1$ the composite of the top
map and the quotient map is null as a module map. Indeed it is
zero on the bottom generator and the possible ambiguity is in
$\pi_{m|v_j|+1}(P/v_j)=0$.

For a triple form the homotopy pullback in modules
\[
    P/(u^{t+1},v,w^{c+1})\longrightarrow
                 P/(u,v,w)\longleftarrow P/(u,v^{b+1},w).
\]
Here each slash with a list denotes the tensor of the indicated
one-variable quotients. The map from the sum to the middle is
surjective on homotopy, so the homotopy of the pullback is the
ordinary pullback of graded modules. Its monomial description
is \eqref{blockring}, over the polynomial ring in the other
variables and the original base ring before reduction modulo $2$.
The tensor of the top maps for $u,w$ and the identity on the
$v$-quotient gives the $x_n$ map into the first term from
$\Sigma^{D_n}P/(u,v,w)$. The composite into the middle is null
by the preceding calculation. Use zero into the other term and
lift to the pullback. Likewise the top map for $v$ gives the
$y_n$ map.

Tensor the first $n$ pullback blocks with $P/2$ and ordinary
exponent-one quotients for all unused variables, including all
later triples. Shift by $-d_n$. This is $C_n$. To justify the
homotopy calculation, when adjoining a block the variables in
that block are still polynomial variables on the earlier module.
On tensoring its pullback diagram with this module the three
quotients are therefore ordinary quotients on homotopy and the
difference map is still onto. Exactness then gives the claimed
monomial basis. For infinite lists of ordinary quotients use
the sequential homotopy colimit, adding one variable at a time
by the quotient unit. Equivalently one can factor out the chosen
finite block first and use the same remaining tensor on both sides
of each top map. In making this comparison we may reorder the finite factors
using the braiding, compatible with the quotient units at subsequent
stages. The maps of each block after tensoring are linear over $P_*$
on homotopy. Their values on the generator follow by projecting to
both arms of the pullback. This projection is injective on homotopy
by the surjectivity just noted. Thus the two maps have the required
effect, and their images are independent by the monomial basis. No multiplication
on the pullback modules is required.
\end{proof}

\subsection{The coefficient triangle}
For one of the three diagrams $\mathcal V$ above, write
$V[C]$ for a wedge of copies of $C$ on a chosen basis of $V$.
Use a cofibre presentation for $M(\mathcal V)$ with generators
and relations
\begin{equation}\label{modules}
  \bigvee_{n\ge1}\big(V_n[C_{n-1}]\vee V_n[C_{n-1}]\big)
         \longrightarrow \bigvee_{n\ge0} V_n[C_n]
         \longrightarrow M(\mathcal V).
\end{equation}
The two terms on the source at level $n$ map by $i_n^x,i_n^y$
at level $n$ and by $-a_n,-b_n$, respectively, at level $n-1$.
All the index maps needed here carry basis vectors to basis vectors
or zero. This uses actual identity or zero maps on summands.

On homotopy the first map is injective by considering the largest
level present in a finite sum and applying Lemma~\ref{blocks}.
Thus homotopy is precisely the graded quotient, in which
\[
      (x_n r)\otimes v=r\otimes a_n v,\qquad
      (y_n r)\otimes v=r\otimes b_n v
           \qquad(r\in R_{\le n-1},\ v\in V_n).
\]
The right sides are read one level lower. In particular $\mathfrak a$ kills
all homotopy groups. For the subdiagram, middle diagram and quotient
diagram, the presentations are split on the two wedge terms and
their differentials are block triangular. Taking cofibres gives
\eqref{targettriangle} for
\[
 Z=M(\mathcal Z),\qquad E=M(\mathcal E),\qquad Y=M(\mathcal Y).
\]
One can take a pointwise split sequence of arrows, with the
off-diagonal term the specified map in the presentation for
$\mathcal E$, and then apply the exact cofibre functor. The short
exact sequence on homotopy follows also from injectivity of the
relation maps and the snake lemma.

\begin{lem}[The degree calculation]\label{degree}
The modules have countable homotopy concentrated in even degrees
$\le0$, and $Y$ has finite homotopy groups in each degree. For each
fixed integer $r$ and all sufficiently large $n$ there are
identifications
\begin{equation}\label{degreecalc}
       \pi_{r-d_n}M(\mathcal V)=(R_\infty)_r\otimes_k V_n .
\end{equation}
For $r=0$ they hold at every $n$. In these identifications
multiplication by $x_n,y_n$ to the previous level is given by
$a_n,b_n$ on $V_n$, whenever both levels are in the stable range.
\end{lem}
\begin{proof}
The finite presentation through level $n-1$ embeds on homotopy
into the one through $n$, by independence of the top monomials.
A complementary vector space consists of $V_n$ times the monomials
whose last block is neither top monomial. It has degrees at most
$-|v_{i_n}|$ after shifting. Thus in any fixed degree only finitely
many levels contribute, giving the first assertions. At degree
$r-d_n$ the levels above $n$ contribute nothing for large $n$
by \eqref{sparse}. The levels below $n$ have degrees at least
$-d_{n-1}$ and so also do not contribute. The degree-$r$
monomials are exactly those of $R_\infty$ in that degree and use
only earlier blocks. Each graded piece of $R_\infty$ is finite.
For $r=0$ this argument works from the start. The formulas for
multiplication follow from the relations.
\end{proof}
\subsection{Maps from the underlying spectrum of \texorpdfstring{$P$}{P}}
We now use the ordinary stable homotopy category. Put
$T_n=\Sigma^{-d_n}P$. A map $T_{n-1}\to T_n$ will be given
by multiplication by $x_n$ or $y_n$. For a coefficient module
$M$ in the triangle we must compute maps from these stages as
\emph{spectra}.

\begin{lem}\label{ordinary}
There is a product identification
\[
 [\Sigma^j T_n,M]=
   \prod_{\alpha}\pi_{j+|\alpha|-d_n}M
\]
where $\alpha$ ranges over the monomials in the usual polynomial
generators of $P_*P$ over the left unit, including $1$.
Under this identification precomposition with either of the
two stage maps is componentwise multiplication by $x_n$ or $y_n$,
respectively. The identification is natural for maps of
coefficient modules.
\end{lem}
\begin{proof}
The left $P$-module $P\sm P$ is a wedge of the suspensions
$\Sigma^{|\alpha|}P$. Indeed realize the monomial basis on homotopy
by free module maps. Their wedge is a homotopy isomorphism by
the polynomial description of $P_*P$ \cite[Theorems 4.1.18--4.1.19]{Rav}. The free-forgetful
adjunction gives the product, and the coordinate of $1$ is
restriction along the sphere unit. Multiplication on the second
factor is given by the right unit $\eta_R$, so in general the
matrix on these monomials need not be diagonal.

Use the usual congruence
\[
 \eta_R(v_j)-\eta_L(v_j)
       \in (2,\eta_L(v_1),\ldots,\eta_L(v_{j-1}))P_*P
\]
from the Brown--Peterson formulas \cite[Theorem 4.3.2]{Rav}, see also \cite[Recollection 2.1]{Pu}. Work modulo
$\eta_L(\mathfrak a)$, since coefficients in $\mathfrak a$ act by zero on $\pi_* M$.
In the notation of block $n$, raising to the power $t$ kills
all earlier variables. Thus $u_R^t=u_L^t$ and
$w_R^t-w_L^t\in(u_L^t,v_L^t)$. Multiplication by $u_L^t$
kills this last ideal by $u^{t+1}=uv=0$. Taking the remaining
power $c/t$ and multiplying by $u_L^t$ gives $(x_n)_R=(x_n)_L$.
For $v$ take the power $2t$, killing $u$ as well, and use
$2t\mid b$. Thus $(y_n)_R=(y_n)_L$. On multiplying any monomial
$\alpha$ the difference from the diagonal matrix has every
coefficient in $\mathfrak a$. Each such expansion is finite. A map out of
the free module is specified by its components even for an
infinite wedge, proving the assertion.
\end{proof}

\subsection{Testing the linear systems}
Fix $r_m:L\to H$ as in \eqref{tau}. Use chosen bases and lift
every matrix entry to $0$ or $1$ as an integer. Put $c_0=0$ and
$c_n=r_{n-1}$ for $n\ge1$ in this paragraph and below. Form
\[
                  D=\bigvee_{n\ge0}\big(L[T_n]\vee H[T_n]\big).
\]
Here the notation only specifies a wedge, with matrices lifted as
just described. To define $d:D\to D$, start with the
identity at each level, subtract the transition to
the next level given by $x_{n+1}$ on $L$ and $y_{n+1}$ on $H$,
and subtract $c_n$ from the $L$ summand to the $H$ summand on
the same level. Take $X=X(r)$ to be its cofibre. These are
ordinary spectra and maps. No assertion that $2$ kills $T_n$
is needed.

For $M=Z,E,Y$ let $d^*_j(M)$ be precomposition by $\Sigma^j d$
on $[\Sigma^j D,M]$. By Lemma~\ref{ordinary} this is a product
over $\alpha$ of operators on sequences $(\ell_n,h_n)$ of
linear maps from $L,H$, respectively, into
$\pi_{j+|\alpha|-d_n}M$. The use of $k$ here is justified by
the exponent of the latter groups. At fixed $\alpha$ set
$r=j+|\alpha|$ and $F_r=(R_\infty)_r$. Discard finitely many
initial levels to use Lemma~\ref{degree}, so the two transitions
are $a_{n+1},b_{n+1}$ tensored with $F_r$. In the tail the
operator is
\begin{equation}\label{operator}
 (\ell_n,h_n)_n\longmapsto
 \left(\ell_n-a_{n+1}\ell_{n+1}-h_n c_n,\
                       h_n-b_{n+1}h_{n+1}\right)_n .
\end{equation}
Deleting the initial levels preserves the kernel and cokernel,
since a prescribed tail and prescribed earlier right-hand sides
determine the earlier variables uniquely by backward substitution,
first $h_n$ then $\ell_n$. These identifications are compatible
with the coefficient maps.

\begin{lem}[The boundary on ordinary spectra]\label{newboundary}
For $X=X(r)$ the group $[\Sigma^j X,Y]$ is a product, over the
monomials $\alpha$, of $\Hom_k(H,F_{j+|\alpha|})$. The group
$[\Sigma^j X,\Sigma Z]$ is the corresponding product of
$\Hom_k(L,\BB(F_{j+|\alpha|}))$, where
$\BB(F)=F^\omega/F^{(\omega)}$. On each factor the boundary
$\partial_*$ is
\begin{equation}\label{newformula}
      h\ \longmapsto\
              \left(\ell\mapsto[(h r_m(\ell))_{m<\omega}]\right).
\end{equation}
In particular $X\in\Ac(E)$ if and only if $\tau_r$ is bijective.
\end{lem}
\begin{proof}
For $Y$ the $h$-equations in \eqref{operator} are successive
differences with identity transitions, and the $\ell$-equations
determine $\ell_n$ directly. Thus $d^*_j(Y)$ is surjective in
every degree and its kernel on this factor is parametrized by
a constant $h$, with $\ell_n=h c_n$.

For $Z$ the $h$-equations determine $h_n$ immediately. Eliminating
them leaves the successive differences with inclusions on tails
\[
         U_n=\bigoplus_{s>n}F_r e_s,\qquad
                  (v_n)_n\longmapsto(v_n-v_{n+1})_n .
\]
They have zero kernel. Their cokernel on any tail $n\ge N$
is $\BB(F_r)$ by sending $(z_n)$ to
\begin{equation}\label{addition}
             \left[\left(\sum_{N\le n<s} z_n(s)\right)_{s\ge1}\right],
\end{equation}
where $s$ corresponds to $m=s-1$ and the finitely many omitted
entries may be zero. Surjectivity follows by placing an entry
at $s$ in $z_{s-1}$. On a difference the sum telescopes to
$v_N(s)$. Conversely if the sums form a finite-support vector
$v_N$, put $v_n=v_N-\sum_{N\le i<n}z_i$. Each $v_n$ is finitely
supported and zero at $s\le n$. This gives the required preimage.
Apply the exact functor $\Hom_k(L,-)$, which commutes with products.
These computations, the exact sequences of the cofibre of $d$
and exactness of products give the two group identifications.

For the boundary lift the kernel element for $Y$ to the $e_*$
summands for $E$. In the $h$-rows the result of \eqref{operator}
is zero. In the $\ell$-rows the remaining term is
$-e_{n+1}\otimes h c_{n+1}$, the sign being immaterial over $k$.
Formula \eqref{addition} gives \eqref{newformula}.

To justify the connecting calculation in the stable category,
write $p:D\to X$ for the cofibre map and suppress the shift
$\Sigma^j$. A map $f:X\to Y$ is uniquely determined by $fp$.
Lift $fp$ to $w:D\to E$ using surjectivity on this wedge from
Lemma~\ref{ordinary} and the short exact sequence on homotopy.
Then $wd$ lifts to $v:D\to Z$. Complete the resulting commutative
square to a map of the two triangles. Its third component is $f$
by uniqueness. Therefore $\partial f$ is represented by $v$
in the computed cokernel, as claimed. This also shows that no
undetermined phantom component enters the formula.

Since each $F_r$ is finite-dimensional, \eqref{newformula}
is a finite power of the test with $k$ and target $B$. The
factor $j=0,\alpha=1$ has $F_0=k$. Composing with the isomorphism
$\theta$ in \eqref{tau} and using the triangle gives the final
equivalence.
\end{proof}

\subsection{The obstruction for the countable coefficient}
Use the following order for the coordinates of the isomorphism
$\theta:B\to B^3$. Take the subsequences $m=3j+1$, $m=3j$ and
$m=3j+2$ in that order. In particular the operation from the second
coordinate into the first increases the index by one.

\begin{lem}\label{twomaps}
There are $P$-module endomorphisms of $Z$ which, after
suspension, act on the factor $j=0,\alpha=1$ of the target in
Lemma~\ref{newboundary} by postcomposition with
\[
             (a,b,c)\mapsto(a,0,0),\qquad
             (a,b,c)\mapsto(b,0,0),\qquad
             (a,b,c)\mapsto(\mathbf 1_J a,0,0)
\]
in the indicated coordinates, independently of all other factors.
\end{lem}
\begin{proof}
On the diagram $\mathcal Z$ project onto the basis elements
with $s-1\equiv1\bmod 3$ for the first map. Restricting this
projection further to $s-1=3j+1$ with $j\in J$ gives the last.
For the middle map, send
$e_s$ to $e_{s+1}$ if $s-1\equiv0\bmod3$, and to zero otherwise.
These maps preserve every tail and commute with the inclusions.
They define maps of the presentations \eqref{modules}, and hence
maps on the cofibre with the stated action on homotopy. For the shift, a term at position $s$ contributes at
$s+1$ to the sum in \eqref{addition}. The additional index $n=s$
contributes zero there, since $z_s$ has no coordinate at $s$.
This proves the formula on the quotient by finite support. Naturality
of Lemma~\ref{ordinary} prevents mixing with other factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{countthm}]
For every spectrum $C$ the group $[C,Y]$ has a compact topology
in which evaluation on any sphere mapping into $C$ is continuous
to the corresponding finite group. Indeed $Y$ has finite homotopy
in every degree, so is its own double Brown--Comenetz dual
\cite{BC}. Thus
\[
             [C,Y]\cong\Hom_{\Z}(\pi_0(C\sm IY),\Q/\Z)
\]
where $IY$ here denotes the Brown--Comenetz dual. The group in the first variable is
torsion. This follows by rationalization since $IY$ has finite
homotopy in every degree. Its character group is compact in the
topology of pointwise convergence, using the finite subgroup of
permitted values for each element. Naturality gives the asserted
continuity.

Suppose $C\to Y$ is a weak coreflection into
$\Ac(E)$. Choose $\lambda\ge\aleph_1$ with $2^\lambda>|[C,Y]|$
and take $r,x_*$ from Lemma~\ref{closure}. By
Lemma~\ref{newboundary} the spectrum $X(r)$ belongs to $\Ac(E)$,
and there is a map $X(r)\to Y$ with $x_*$ as its unit
component $j=0,\alpha=1$. Factor this map through $g:X(r)\to C$.

Let $D_0\subseteq H^*$ be the image of
\[
     [C,Y]\xrightarrow{g^*}[X(r),Y]\xrightarrow{\mathrm{unit}}H^* .
\]
It contains $x_*$. Its evaluations on a basis of $H$ are
evaluations along sphere maps, by using level zero on the
$H$ summands and the unit of $P$. It is therefore compact, hence
closed, in the product of copies of $k$. Such a linear subspace
is closed under arbitrary pointwise linear operations. On a
finite set of basis positions, applying any such operation to
a family gives the same values as some finite linear combination
of the family. Indeed the restriction of the operation to the
span of finitely many input tuples lies in the span of the
coordinate evaluations there. Closure gives the assertion.

By naturality of the boundary, $\tau_r(D_0)$ is the unit-component
image of $[C,\Sigma Z]$ under restriction along $g$, with the
coordinates reordered by $\theta$. Here we use that
$[C,Y]\to[C,\Sigma Z]$ is onto, since $C\in\Ac(E)$.
Lemma~\ref{twomaps} supplies precisely the operations of
Lemma~\ref{closure}. That lemma now contradicts the choice of
$\lambda$. This proves Theorem~\ref{criterion}\textup{(2)}.
The assertion about $\mathbf L$ follows from Theorem~\ref{pos}.
\end{proof}

\begin{rem}
The coefficient $E$ belongs to $\Loc(Hk)$, since each $C_n$
has a finite Postnikov filtration with finite $k$-vector spaces
and \eqref{modules} uses only wedges and a cofibre. It is
unbounded below. In fact at $r=0$ in \eqref{degreecalc} it has
countably infinite homotopy groups at all degrees $-d_n$. In particular one cannot use degreewise finiteness of
the coefficient itself to run the compactness argument for $Y$.
\end{rem}

\subsection{Failure at an ordinary telescope}
Let $T_x$ be the telescope of the $T_n=\Sigma^{-d_n}\BP$
along $x_n$ in this section and $T_y$ the corresponding
telescope along $y_n$. The unit-component calculation has two
further consequences.

\begin{prop}\label{ordinarytest}
Assume the hypotheses of Theorem~\ref{criterion}. There is
no weak coreflection at $T_x$ into $\Ac(E)$.
\end{prop}
\begin{proof}
Projection of the defining matrix for $X(r)$ onto the $L$
part, followed by selection of the row in Lemma~\ref{closure},
gives a map $X(r)\to T_x$. Use Lemma~\ref{newboundary}
with $L=k$, $H=0$ to choose a map $T_x\to\Sigma Z$ whose
unit component in the $\theta$ coordinates is $([1],0,0)$
and whose other components vanish. The composite has unit
component $\tau_r x_*$. Indeed the cokernel calculation on
the $L$ summands is natural under the given projection.

If $C\to T_x$ were a weak coreflection, choose $\lambda$
as in the proof of Theorem~\ref{countthm} and factor the first
map through $g:X(r)\to C$. The composite $C\to T_x\to\Sigma Z$
lifts to $Y$ by acyclicity of $C$. Its pullback along $g$
has unit component $x_*$ by injectivity of $\tau_r$.
This gives the same subspace $D_0$ and contradiction as in
that proof.
\end{proof}

\subsection{The same coefficient on spaces}
\begin{prop}\label{boundedabove}
Let $D$ be a spectrum for which $D/p$ is bounded above for every
prime $p$, with possibly different upper bounds. On bounded-below
spectra $X$ the condition $X\in\Ac(D)$ is an ordinary homology
vanishing condition. The fields that must be tested are
\[
  \{\mathbb F_p:D/p\ne0\}
    \quad\text{and also }\Q\ \text{if } F(H\Q,D)\ne0.
\]
Thus $D^*$-localization of simplicial sets exists in $\ZFC$.
For the countable $E$ of Theorem~\ref{countthm} the only field
required is $\F$.
\end{prop}
\begin{proof}
Here $D/p$ is the cofibre of multiplication by $p$ and $F$ denotes
the function spectrum. It suffices to test by all $D/p$ and by
$F(H\Q,D)$. Indeed acyclicity for $D$ implies both tests by exactness
and by writing $H\Q$ as a telescope.
Conversely, if maps into every shift of all $D/p$ vanish,
the function spectrum $F(X,D)$ is rational, so mapping out of $H\Q$
recovers it. The other test then suffices by adjunction. A nonzero
rational coefficient detects exactly the rationally nonzero spectra
by the splitting of rational spectra.

Fix $p$ with $D/p\ne0$. If $X/p=0$, multiplication by $p$ acts
invertibly on maps from $X$ and nilpotently on maps into $D/p$,
so the test vanishes. Here $p^2$ kills a cofibre of $p$ by
factoring the first $p$ through the connecting map and using the
triangle. If $X/p\ne0$, let $n$ be its bottom nonzero homotopy
degree and $m$ the top nonzero degree of $D/p$. A nonzero map
$\pi_n(X/p)\to\pi_m(D/p)$ exists through $\mathbb F_p$ since both
groups are nonzero and killed by $p^2$. There is a composite
\[
 X/p\longrightarrow\Sigma^n H\pi_n(X/p)
    \longrightarrow\Sigma^n H\pi_m(D/p)
    \longrightarrow\Sigma^{n-m}(D/p)
\]
using the bottom Postnikov quotient and the top connected cover.
It is nonzero on $\pi_n$. Hence $X$ cannot be acyclic for $D/p$.
For bounded-below $X$, vanishing of $X/p$ is equivalent to
vanishing of $H\mathbb F_p\sm X$. Indeed in the nonzero case
the bottom homotopy of $X/p$ has nonzero reduction modulo $p$,
and the bottom Hurewicz isomorphism gives nonzero mod-$p$
homology of $X/p$.

For a map of spaces the cofibre of the suspension spectra (after
adjoining disjoint basepoints in the unpointed convention) is
connective. Apply homological localization \cite{BoS} at the wedge
of the indicated field spectra. In the case $D=E$ the homotopy
groups are killed by $2$, nonzero, and bounded above. Hence $E/p=0$
for odd primes, and $E/2\ne0$. Also $F(H\Q,E)=0$, for instance
by writing $H\Q$ as the rational telescope of the sphere. The
inverse systems on homotopy have composites eventually zero and
thus zero limit and first derived limit.
\end{proof}

\begin{cor}[A restriction on counterexamples]\label{spherecase}
Suppose that, for every prime $p$ and integer $j$, the groups
$\pi_j(D)/p$ and $\pi_j(D)[p]$ are finite. Then $\Ac(D)$ is
homological in $\ZFC$. In particular the sphere spectrum cannot
witness failure of cohomological localization in any of the models
of Theorem~\ref{three}.
\end{cor}
\begin{proof}
The first paragraph of the proof of Proposition~\ref{boundedabove}
works for arbitrary $X$. Set $Q_D=H\Q$ if $F(H\Q,D)\ne0$ and
$Q_D=0$ otherwise. We claim that
\[
    \Ac(D)=\left\{X:X\sm\left(Q_D\vee
                         \bigvee_{p\ \mathrm{prime}}I(D/p)\right)
                                      \simeq0\right\},
\]
where $I$ denotes Brown--Comenetz duality. Indeed $\pi_j(D/p)$ is
an extension of $\pi_{j-1}(D)[p]$ by $\pi_j(D)/p$, hence finite.
Thus $D/p\simeq I I(D/p)$, and testing maps into all shifts of this
double dual is equivalent to smashing with $I(D/p)$ and testing
for zero, since $\Q/\Z$ is a cogenerator. This proves the formula.
The sphere has finitely generated homotopy in each degree.
\end{proof}

\section{Interpolation from operations of smaller arity}\label{interp}
We now turn to the hypotheses of Theorem~\ref{criterion}. The
following interpolation step reduces the calculation of every
linear map on products to a single operation at each of unboundedly
many arities.

For an infinite cardinal $\nu$ consider a linear functional
\begin{equation}\label{large}
                 l_\nu:k^\nu\to k,\qquad l_\nu(e_i)=1
                               \quad(i<\nu).
\end{equation}
Algebraic existence alone is trivial. We need such functionals
calculable by \eqref{comp}. By setting unused inputs to zero one
functional works at all smaller arities.

\begin{lem}[Interpolation]\label{interpolate}
Let $J$ have size at most $\nu$ and $D\subseteq k^J$ be a vector
subspace surjecting onto every finite subproduct. If $D$ is
closed under pointwise application of $l_\nu$, then $D=k^J$.
\end{lem}
\begin{proof}
Prove surjectivity on arbitrary projections by induction on their
infinite size $\rho\le\nu$. Index such a projection by $\rho$ and
fix desired coordinates $a_i$. Construct vectors $d_i\in D$ in
order $i<\rho$. Require that $d_i$ be zero at all earlier coordinates.
At coordinate $i$ calculate
\[
    c_i=l_\nu((d_j(i))_{j<i}\text{ extended by zeros}).
\]
Prescribe $d_i(i)=a_i-c_i$. This uses fewer than $\rho$ coordinates,
hence is possible by induction, including the finite case.
Apply $l_\nu$ to the family $(d_j)_{j<\rho}$ padded by zeros.
At $i$ all later vectors vanish. Linearity and $l_\nu(e_i)=1$
give exactly $a_i$. This uses no expansion of an infinite vector
as a sum of its coordinates.
\end{proof}

\begin{cor}\label{all}
Suppose there are calculable functionals \eqref{large} for
arbitrarily large cardinals $\nu$, and an invertible system
\eqref{matrix} of size $\aleph_1$ with both index sets of that
cardinality. Then (U) holds.
\end{cor}
\begin{proof}
For $F:k^I\to k$ choose $\nu\ge |k^I|$. On a vector-space basis
$J$ of $k^I$ consider the subspace of scalar functions given by
calculable linear functionals. It contains finite sums of input
coordinates, which realize arbitrary values on finite subsets of
$J$, by independence and finite-dimensional duality. It is closed
under the indicated operations by the calculation rules.
Lemma~\ref{interpolate} realizes the values of $F$ on the basis.
Both maps are linear, hence equal on the entire product. Compute
each output coordinate in parallel for a vector-valued map.
\end{proof}

We will also use a size-controlled version. If $|k^I|\le\mu$,
with $\mu\ge\aleph_1$ and $l_\mu$ calculable at size $\le\mu$,
the proof works with calculations of size $\le\mu$ provided the
output set has size $\le\mu$. The same induction works when
linear forms are required to be well-founded terms built from
coordinates, finite sums and the given operations. Indeed this
class of terms is closed under the operations and has at most
$\mu$ nodes per term.

\section{The systems required at a successor cardinal}\label{ladder}
Let $\lambda=\mu^+$ with $\mu$ infinite and put $\eta=\cf(\mu)$.
Assume $\GCH$ and no weakly inaccessible cardinal below $\lambda$.
In particular $\mu$ is $\aleph_0$, a successor, or a singular
cardinal. For an infinite regular $\eta$ set
\[
       B_\eta=k^\eta/k^{(<\eta)},\qquad
       k^{(<\eta)}=\{v:|\su v|<\eta\}.
\]
Thus $B_\omega=B$. At this step assume that for every uncountable
successor cardinal $\rho\le\mu$ we already have a calculable
$l_\rho$ with a calculation of size at most $\rho$. If
$\mu\ge\aleph_1$ we also have the $\aleph_1$ system of
Section~\ref{lin}. At $\mu=\aleph_0$ neither is required.

A term on $\delta$ is a well-founded expression formed from scalar
coordinates indexed below $\delta$, zero, finite sums, and the
available $l_\rho$. It gives a linear map on $k^\delta$.
We use only trees of size at most $\mu$. If $\mu$ is singular
each individual arity is $<\mu$, although the total size may be
$\mu$. Syntax and chosen old operations are part of the ground data.

Let $S\subseteq\{\delta<\lambda:\cf\delta=\eta\}$ be nonreflecting,
in the sense that $S\cap\alpha$ is nonstationary in every
$\alpha<\lambda$ of uncountable cofinality. At $\delta\in S$ take
a ladder of terms
\begin{equation}\label{pivot}
       y_{\delta i}(x)=x(\xi_{\delta i})+t_{\delta i}(x),
                  \qquad i<\eta ,
\end{equation}
where $\xi_{\delta i}$ increases strictly and cofinally to
$\delta$, and $t_{\delta i}$ uses only indices $<\xi_{\delta i}$.
Call $\xi_{\delta i}$ the pivot. No lower bound is imposed on the
other indices. We want
\begin{equation}\label{unif}
   D:k^\lambda\longrightarrow B_\eta^S,\qquad
              x\longmapsto ([(y_{\delta i}(x))_{i<\eta}])_{\delta\in S}
                \quad\text{bijective}.
\end{equation}
For a colouring $a:S\times\eta\to k$, a uniformizer is $x$ with
$y_{\delta i}(x)=a(\delta,i)$ for all sufficiently large $i$
on each ladder separately. We call a uniformizer of zero homogeneous.
Regularity of $\eta$ identifies bounded error with support of size
$<\eta$.

The choice of cofinality is forced by a prediction obstruction.
For uncountable $\mu$ with $2^\mu=\mu^+$, Shelah's theorem
\cite[Theorem 1.8]{Rin} gives diamond on each stationary subset
of $\mu^+$ disjoint from cofinality $\cf\mu$. The following
observation explains why even weak diamond would be a problem.

\begin{lem}[Where prediction fails]\label{nopredict}
If \eqref{unif} is onto, then $\Phi_\lambda(T)$ fails for every
stationary $T\subseteq S$. If \eqref{unif} is also one-to-one,
then $S$ is stationary.
\end{lem}
\begin{proof}
For $\delta\in T$ colour $z\in{}^\delta 2$ by the eventual value
of $y_{\delta i}(z)$, using zero if that sequence is not eventually
constant. A predictor $d$ is contradicted by a uniformizer of the
colouring constant $1-d(\delta)$ along each such ladder and zero
on the remaining ladders. For the stationarity assertion, if a club
missed $S$, begin with $x(0)=1$. Extend a homogeneous assignment
to the first larger club point and then along the club using the
extension lemma below. Unions at limit points require no new ladder
since the club misses $S$. This gives a nonzero homogeneous assignment.
\end{proof}

\begin{lem}[Extension]\label{extend}
A function $x:h\to k$ uniformizing a given colouring on all
$\delta\le h$ in $S$ extends to such a function on any
$h'\in(h,\lambda)$, including the ladder at $h'$ if present.
\end{lem}
\begin{proof}
The ladders of pivots with $h<\delta\le h'$ can be thinned by
deleting bounded initial segments so that their remaining pivots
are pairwise disjoint and at least $h$. Here are details of this
freeness argument. Prove the assertion on bounded intervals by
induction on the upper endpoint $\alpha$. At a successor there
is no ladder at the endpoint. At a limit choose a continuous
increasing cofinal sequence starting at the lower endpoint, with
all later terms outside $S$. Use nonreflection when cofinality
is uncountable, and successors along an $\omega$-sequence otherwise.
Apply induction on the consecutive subintervals, discarding
initial segments below their left endpoints. There is no ladder at
any internal cut. If $\alpha\in S$, reserve its own tail first.
Each lower ladder meets the pivot set of this last ladder in a
bounded set of its own indices. Indeed the latter has fewer than
$\eta$ points below any smaller ordinal, and $\eta$ is regular.
Discard these additional bounded initial segments. This proves the
claim, with the endpoint ladder included.

Now fill the coordinates in increasing order. At a retained pivot
all lower terms can be evaluated and there is exactly one required
value of the new coordinate. Put zero at the unused coordinates.
\end{proof}

\begin{prop}[One forcing step]\label{step}
Under the hypotheses of this section there is a forcing of density
at most $\lambda^+$, with the $\lambda^+$-chain condition, adding
no new sequences of ordinals of length $<\lambda$, which produces
a system \eqref{unif}. The forcing is strategically closed for
constructions of length $<\lambda$ in the explicit sense proved
below. It preserves cardinals and $\GCH$.
\end{prop}
We prove this in Sections~\ref{force}--\ref{fusion}. First we
verify the input for the next successor.

\begin{prop}[Extracting a new operation]\label{extract}
Given \eqref{unif}, the extension has a calculable $l_\lambda$
of size at most $\lambda$. At $\lambda=\aleph_1$ it also has
the invertible system required for exact scalar equations.
\end{prop}
\begin{proof}
\step{Finding disjoint inputs}
Write $b_\xi$ for the rows of $D^{-1}$. The row $b_0$ is not
determined by $<\lambda$ input coordinates. Indeed any such
set of ladders is bounded, so by Lemma~\ref{extend} a function
with $x(0)=1$ can uniformize zero there. Extend it arbitrarily
to $\lambda$. The resulting $Dx$ vanishes on the specified
coordinates, but $b_0(Dx)=1$.

We claim some row $b_\xi$, possibly different from $b_0$, has
$\lambda$ pairwise disjoint sets of size $<\lambda$ supporting
inputs of value one. Otherwise, for each row take a maximal disjoint
family of such sets. Its union $K_\xi$ has size $<\lambda$ by
regularity. On every input of support $<\lambda$ the row agrees
with its truncation to $K_\xi$, by subtracting that truncation.
Let $B_0$ be the resulting operator of truncated rows.
Then $D B_0$ is the identity on small supports. Each row of $D$
uses only indices $<\delta$ at its ladder $\delta$, so each row
of $D B_0$ is determined by $<\lambda$ coordinates. Truncating
to those coordinates and the identity coordinate shows $D B_0=1$
on every input. Hence $B_0=D^{-1}$, contradicting the property
of $b_0$.

Take disjointly supported inputs $a_j\in B_\eta^S$, $j<\lambda$,
of value one under the row found. For $z\in k^\lambda$ form $a(z)$
by using $z_j a_j$ on the $j$th support and zero elsewhere.
Then $l_\lambda(z)=b_\xi(a(z))$ has \eqref{large}.

\step{Calculating that operation}
If $\lambda=\aleph_1$, every term is a finite sum. Thus $D$
itself is of the form \eqref{matrix}. We have $|S|=\lambda$
by the disjoint inputs. The equations $Dx=a(z)$ give the
calculation, using fixed representatives of the $a_j$ with zero
representing zero. Each scalar slot on the right uses at most
one $z_j$.

For larger $\lambda$, replace each occurrence of a term by the
calculations already available, with fresh variables. If
$\eta=\omega$, the main rows remain of type \eqref{matrix}.
Arbitrary auxiliary right-hand sides add known translations to
these rows and $D$ remains the operator on the main variables.
Here and in the next case all calculations of terms have size
at most $\mu$.

Suppose $\eta>\omega$. Since $\eta$ is regular and there is no
weakly inaccessible below $\lambda$, write $\eta=\nu^+$.
By $\GCH$ the vector spaces $k^\nu$ and $k^{(<\eta)}\subset k^\eta$
both have dimension $\eta$. For the latter, count its bounded
supports using the $\eta$ initial segments and use the coordinate
vectors for the lower bound. Choose a linear isomorphism
\[
                         J:k^\nu\longrightarrow k^{(<\eta)}.
\]
Viewed as a map to $k^\eta$, it has a calculation of size at most
$\eta$ by the size-controlled form of Corollary~\ref{all}, since
$|k^\nu|=\eta$ and $l_\eta$ is available. For each $\delta$ introduce
independent variables $u_\delta\in k^\nu$ and require the exact
scalar equations
\[
             y_{\delta i}(x)+(J u_\delta)_i =
                  \widehat{a(z)}_{\delta i}\qquad(i<\eta).
\]
Use the fixed representatives above, so each right side is a
scalar input or zero. With arbitrary translations of these equations
solve first modulo bounded error by $D$, then uniquely for each
$u_\delta$ by $J$. The auxiliary calculations contribute only known
translations when given arbitrary right-hand sides. Encode the
exact scalar equations by the $\aleph_1$ system as in
Section~\ref{lin}. This proves unique solvability in the required
sense. All variables and rows together have size at most $\lambda$.
\end{proof}

\section{Adding the ladders and the solutions}\label{force}
We prove Proposition~\ref{step}. All forcing in this and the next
two sections is set forcing over the model at the start of this
cardinal step. The forcing adds its own nonreflecting set. This
allows us to keep new limit points out of that set during ordinary
closure constructions and to put just one selected limit into it
for the proof of uniqueness.

\subsection{The first step at \texorpdfstring{$\aleph_1$}{aleph one}}
At $\lambda=\aleph_1$, $S$ consists of countable limit ordinals.
A ladder term has the form $x(\xi_{\delta i})$ plus a finite sum of
earlier values. It is the \emph{maximum} index that must tend to
$\delta$. If all indices in each term eventually escaped every bounded
initial segment, a nonzero finitely supported $x$ would uniformize zero.

Here is the proof at this first cardinal in outline. First add initial
segments of the ladders with a common upper endpoint kept outside $S$.
Then consider names for colourings one by one. Only a colouring
without a solution needs a new coordinate, whose approximations are
functions on the current initial segment. A descending construction
of countable length has a bound when its limit height is kept outside
$S$. This supplies the existence argument. Uniqueness calls for the
opposite choice at one limit.

Suppose a name for a nonzero homogeneous solution first appears at a
certain stage. At round $n$ keep a finite list of active coordinates
and allow both possible values of each as yet unknown colour at the
new ladder. Share the conditions on precisely the prefixes where the
choices agree. On any finite list of branches, independence of the
named functions permits a single finite linear form taking prescribed
values on the active solutions and value one on every proposed
homogeneous solution. We give that form a fresh largest index.
After countably many rounds, put the limit height in $S$. At each
active coordinate use the bits of its own colouring to select the
branch. The prescribed values then keep all earlier solutions legal
and force the proposed homogeneous solution to fail on the entire
new ladder.

For larger $\lambda$ the list of branches at a round can be infinite.
The extra input is Lemma~\ref{interpolate}, used on the list of
branch values in Lemma~\ref{ind}. In particular the first step
requires no calculation inherited from a smaller cardinal.
The use of ladders and the separation between existence and uniqueness
are related to the constructions in \cite{ES,SV}.

\subsection{Forcings of common height}
Use smaller conditions for stronger conditions. Define forcings
$\Pp_\tau$ for $1\le\tau\le\lambda^+$ recursively.
The first coordinate of every condition consists of two pieces of data.
\begin{itemize}
\item a height $h<\lambda$ and a set $S_p\subseteq h$ of ordinals
of cofinality $\eta$, nonreflecting at every $\alpha\le h$ of
uncountable cofinality,
\item a ladder \eqref{pivot} at each member of $S_p$.
\end{itemize}
This decides the set and the ladders \emph{through} $h$, so $h$
is kept out of the set. Order these data by end extension, respecting
the decision at the old endpoint. This is $\Pp_1$.
Write $S,y$ for the generic set and ladders.

For $1\le\beta<\lambda^+$ take by bookkeeping a $\Pp_\beta$-name
$\dot a_\beta$ for a function $\lambda\times\eta\to k$.
Only the values on $S\times\eta$ will matter. Coordinate $\beta$
is active if, in the $\Pp_\beta$ extension, there is no uniformizer
for that colouring. Otherwise it is inactive.

In addition to coordinate zero, a condition $p\in\Pp_\tau$ has a
support $u_p\subseteq[1,\tau)$ of size at most $\mu$. At
$\beta\in u_p$ it has a $\Pp_\beta$-name $p(\beta)$ such that
$p\res\beta$ forces the following.
\begin{enumerate}
\item If active, the value is a function $h\to k$ uniformizing
$a_\beta$ on all ladders through $h$.
\item If inactive, the value is empty.
\end{enumerate}
The height is the same at every supported active coordinate.
Restrictions keep coordinate zero and restrict the support and
entries. The order requires end extension at zero, increasing
support, and forced extension of every old entry by the corresponding
stronger prefix. Names for functions on $h$ and for the inactive
value can always be taken from a fixed set of names, by using
antichains for the individual values and a flag. We may include
canonical names for ground-model entries. Thus these are set posets,
or preorders with the usual separative interpretation. At a limit
we use exactly this definition, including the common height
requirement.

\begin{lem}[Lifting and bounds]\label{lift}
Restriction to any nonempty prefix is a projection. Conditions can
be extended to arbitrary larger heights below $\lambda$ and to
include prescribed sets of at most $\mu$ coordinates. Every
$\Pp_\tau$ adds no new sequences of ordinals of length $<\lambda$.
\end{lem}
\begin{proof}
These assertions follow inductively. Suppose a prefix has been
strengthened. At the new height extend all remaining entries in
order, by names. At each active coordinate the earlier forcing
preserves the small cardinals and cofinalities by induction.
The old entry has a uniformizing extension by Lemma~\ref{extend}
in the prefix extension. A new entry starts empty. Use the maximum
principle to choose names conditional on activity, with arbitrary
defaults away from the prefix. At limits the common height and
support bound are preserved. This gives a lift with exactly the
specified prefix. In particular at zero one can first lengthen
the height without adding any ladders. These arguments use only
the earlier prefix forcings, so establish the projection and
extension assertions before distributivity at the current stage.

Here is the bound construction giving distributivity. In a descending
sequence of length $<\lambda$ we can take strictly increasing heights
at successor steps, meeting arbitrary dense open requirements.
At every nonzero limit take the supremum $h$ of the preceding
heights, union of the first coordinates with $h$ excluded, and
union of the supports. The earlier cut heights form a club in $h$
if its cofinality is uncountable, since at intermediate limits
we used the exact suprema. All these points are outside the union
of the sets $S_p$. Nonreflection at smaller ordinals has already
been decided. Recursively along the support take names for unions
of the entries on the active alternative and empty entries otherwise.
The new prefix extends all earlier prefixes, so it forces a chain
of end extensions on this alternative. Every ladder below $h$ is
covered eventually and there is no ladder at $h$. This verifies
membership and the lower-bound property. The same construction
works for $\Pp_1$ without the additional entries.

Meeting successive dense requirements deciding the terms of a
sequence proves the last assertion. We will also use this as a
strategy at limit moves. After arbitrary successor strengthenings
one may take the indicated bounds at every nonzero limit, inserting
strict height increases whenever needed. For a sequence with
repeated heights the same rule works. If it eventually has constant
height, the first coordinate is eventually fixed and the entries
are forced to agree after they appear.
\end{proof}

All projections above are complete in the sense that any stronger
prefix lifts with equality on that prefix. For statements absolute between the prefix and full
extensions, a decision about earlier names is already forced by the
prefix. Indeed a stronger prefix forcing the contrary would lift.
We use this for membership, equality and evaluation of fixed functions.
Activity is always the value of the flag defined in the relevant
prefix extension. Later extensions are not asked to recompute it. In particular the generic at an earlier stage is the
restriction of the full generic. An active coordinate gives a
total function $f_\beta$ in the extension at $\beta+1$, by the
height and support assertions. It is new since it uniformizes
$a_\beta$. We use the zero function as a harmless name on the
inactive alternative.

\begin{lem}[Density and bookkeeping]\label{cc}
All $\Pp_\tau$ have dense subsets of size at most $\lambda^+$ and
satisfy the $\lambda^+$-chain condition. The names $\dot a_\beta$
can be scheduled so that every colouring in the final model has a
uniformizer. These forcings preserve cardinals and $\GCH$.
\end{lem}
\begin{proof}
Call a condition concrete if its prefix decides activity and its
entry is a ground-model value at every supported coordinate.
To obtain a concrete extension, make a continuous construction
as in Lemma~\ref{lift} of length $\mu$, including the bound at
the end. Visit each coordinate appearing in the supports cofinally
often. For example enumerate each new support by at most $\mu$
indices and schedule all triples of stage, index and repetition
at distinct later ordinals below $\mu$. This is possible even for
singular $\mu$. Enumerate the triples in order type $\mu$ and
assign an unused slot above the stage and the repetition.
At a visit to $\beta$, strengthen the prefix to decide activity
and the entire current entry of its \emph{old} height, using
distributivity of $\Pp_\beta$. Lift this strengthening, allowing
names of the new height. At the final bound the old values
decided at visits have cofinal domains on the active alternative.
Their union is a ground-model entry. In increasing order on
the support use these concrete unions, whose prefixes force
extension of all old entries. This proves density. Uniform heights
during the construction justify the intermediate bounds even
when some coordinates have not yet been visited.

There are at most $\lambda^\mu=\lambda$ options for coordinate
zero, including the codes of the terms. A concrete entry also has
at most $\lambda$ options. There are at most
$(\lambda^+)^\mu=\lambda^+$ supports. From $\lambda^+$ concrete
conditions thin to the same coordinate zero and a $\Delta$-system
of supports of size $\lambda^+$, using $\lambda^{<\lambda}=\lambda$.
Thin to the same data on its root. Union amalgamates any two,
since the stronger prefixes keep the common concrete entries valid.
This proves the chain condition.

A nice name for a colouring uses at most $\lambda$ concrete
conditions and there are at most $(\lambda^+)^\lambda=\lambda^+$
such names at any stage. At the final stage each such name has
bounded support in $\lambda^+$, since its entries are concrete.
It can be read in an earlier prefix by projection. Schedule
each pair of a stage and a name index later, by a fixed injection
into $\lambda^+$ respecting this inequality. This can be done
recursively on the set of pairs, and the bounds above do not
depend on the bookkeeping chosen. Once a solution is present
it remains a solution. The chain condition and distributivity
preserve cardinals. For $\sigma\ge\lambda$ there are at most
$(\lambda^+)^\sigma=2^\sigma$ nice names for subsets of $\sigma$
in the ground model. Smaller subsets do not change.
\end{proof}

\section{Diagrams of possible solutions}\label{diagrams}
Suppose some stage adds a nonzero homogeneous functional. Let
$1\le\tau\le\lambda^+$ be least such that $p\in\Pp_\tau$ forces
$\dot h:\lambda\to k$ to be nonzero and homogeneous. Strengthen
to decide a coordinate where it is one. For every $1\le\gamma<\tau$
the forcing $\Pp_\gamma$ forces that there is no such functional.
The notion of homogeneity of an earlier function is absolute
after the first coordinate. In particular the terms, which have
size $<\lambda$, use only operations whose domains have not
changed.

\begin{lem}\label{old}
For $1\le\gamma<\tau$, no extension of $p$ forces
\[
           \dot h+\sum_{\beta\in F}\dot f_\beta
                         =\text{a }\Pp_\gamma\text{-name}
\]
for a finite set $F$ of forced active coordinates in $[\gamma,\tau)$.
\end{lem}
\begin{proof}
If $F$ is empty use minimality. Otherwise put $\beta=\max F$.
Here and below the sums are over $k=\F$, so coefficients in
a nontrivial relation may be taken to be one. When $\beta+1<\tau$
the equation puts $\dot h$ at an earlier
stage. When $\beta+1=\tau$ it writes $\dot h=f_\beta+x$ for a
function $x$ already present before $\beta$ is used. Since $h$
is homogeneous and each ladder term is linear, $x$ uniformizes
$a_\beta$. This contradicts activity. Each contradiction holds
locally under the condition in question, by projection.
\end{proof}

\subsection{Sharing prefixes}
Fix a set $D\subseteq[1,\tau)$ of at most $\mu$ coordinates and
a set of at most $\mu$ distinct label histories, called leaves.
Each leaf $s$ specifies one label at each $\beta\in D$. Labels
can be strings. Only their equality matters. For distinct $s,t$
write $\gamma(s,t)$ for their first different coordinate. A
diagram condition is a tuple $(p_s)_s$ below $p$ with
\[
                     p_s\res\gamma(s,t)=p_t\res\gamma(s,t),
\]
ordered coordinatewise. Thus all first coordinates, including
heights, coincide. A node at $\beta\in D$ is a history through
$\beta$, and at an active node we have a single name for the
corresponding $f_\beta$. Write $h_s$ for $\dot h$ read on a leaf.

\begin{center}
\begin{minipage}{0.94\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=east] at (0.32,0) {$p$};
\draw[line width=.9pt,ink] (0.37,0)--(2.1,0);
\draw[ink,line width=.9pt] (2.1,0)--(4.4,0.87)--(6.6,0.87)
   (2.1,0)--(4.4,-0.87)--(6.6,-0.87);
\draw[densely dotted,gray] (2.1,1.56)--(2.1,-1.56)
  (6.6,1.56)--(6.6,-1.56);
\draw[ink,line width=.9pt] (6.6,.87)--(8.65,1.34)
 (6.6,.87)--(8.65,.4) (6.6,-.87)--(8.65,-.4)
 (6.6,-.87)--(8.65,-1.34);
\foreach \x/\y in {2.1/0,6.6/.87,6.6/-.87}
 \fill[ink] (\x,\y) circle (2.1pt);
\foreach \y/\s in {1.34/00,.4/01,-.4/10,-1.34/11}
 \node[anchor=west] at (8.68,\y) {$p_{\s}$};
\node at (2.1,1.81) {$\beta_0$};
\node at (6.6,1.81) {$\beta_1$};
\node[above,ink] at (5.18,.87) {label $0$};
\node[below,ink] at (5.18,-.87) {label $1$};
\end{tikzpicture}

\small\raggedright
\refstepcounter{figure}\label{fig:branches}\textbf{Figure~\thefigure.} Two labelled coordinates $\beta_0<\beta_1$.
All leaves agree strictly below $\beta_0$. The leaves $00$ and
$01$ share the condition through $\beta_0$ and up to, but excluding,
$\beta_1$. The last digit may therefore be chosen by a
$\Pp_{\beta_1}$-name without changing their common prefix.
\end{minipage}
\end{center}

\begin{lem}[Diagram projections]\label{proj}
Restriction to a nonempty subfamily of leaves is a projection.
The diagram adds no new sequences of ordinals of length $<\lambda$.
Restriction to a shorter iteration prefix, with identical histories
there identified, is also a projection to the corresponding prefix
diagram below the restrictions.
\end{lem}
\begin{proof}
Given a stronger subtuple, copy the new common first coordinate.
Proceed in order along the iteration. At each history through the
current coordinate, if a retained leaf passes through it, copy that
entry and its support decision. It extends the old entry since
they were literally shared. At every remaining history extend
any old entry to the new height by a name as in Lemma~\ref{lift}.
All leaves with this history use the same prefix and the same new
entry. The union of the supports has size at most $\mu$, including
when there are $\mu$ leaves. This does not require the existence
of a longest prefix of agreement with some retained leaf. The same
recursion lifts a stronger shorter diagram by filling the remaining
tails. Finally the bound construction of Lemma~\ref{lift} works
simultaneously, using the same union name on each shared history.
This proves distributivity.
\end{proof}

\begin{lem}[Finite separation]\label{separation}
In a finite diagram fix a leaf $s$ and let
$\gamma=\max_{t\ne s}\gamma(s,t)$, or $\gamma=1$ for a singleton.
If a function of ordinals named along $s$ is forced equal to a
function determined by the other leaves and the prefix of length
$\gamma$ on $s$, it is locally equal to a $\Pp_\gamma$-name.
\end{lem}
\begin{proof}
To be precise, project the tuple to the other leaves and the
length-$\gamma$ prefix of $s$. This is a projection by the
same lifting argument. Above that prefix the tail on $s$ shares
no entry with any other leaf. If its function were not determined
by the prefix, two continuations on $s$ over compatible prefixes
could decide different values at an ordinal. One way to see this
is to pass to the quotient forcing over the prefix. If no pair
of continuations can disagree at any ordinal, the unique values
give a name in the prefix forcing. Otherwise decide the ordinal
and the two values and strengthen to a common prefix.

Lift this common prefix to the other leaves, retaining both
alternatives on $s$. Strengthen the other leaves with the prefix
to decide their proposed value. Both tails on $s$ can still be
extended over the strengthened prefix, lengthening by names up to
its new height. Their conflicting decisions persist. This contradicts
the proposed equality. For a singleton the assertion means equality
with a name from the indicated prefix itself.
\end{proof}

\begin{lem}[Independence and interpolation]\label{ind}
Below any diagram condition deciding activity of the listed nodes,
the functions consisting of all $h_s$ and all distinct active
$f_\beta$-nodes for $\beta\in D$ are linearly independent over $k$.
Suppose the number of these functions is finite when $\mu=\aleph_0$,
at most $\mu$ when $\mu$ is an uncountable regular, and strictly
below $\mu$ when $\mu$ is singular. Given one prescribed bit for each
function and any lower bound $\zeta<\lambda$, a stronger tuple forces
all the prescribed values on one term
\[
                        y(x)=x(\xi)+t(x)
\]
with $\zeta<\xi<\lambda$ and $t$ using indices below $\xi$.
\end{lem}
\begin{proof}
A nontrivial relation uses finitely many functions. By projection
it suffices to look at finitely many leaves carrying them.
If $h_s$ occurs, put it and the terms on the private tail of that
leaf on one side, using the last split $\gamma$ of
Lemma~\ref{separation}. This includes every selected node on
$s$ at a coordinate $\beta\ge\gamma$. All other terms are
determined by the other leaves and the prefix of $s$. Separation contradicts
Lemma~\ref{old}. When $\tau=1$ the only function is the nonzero
$h$. If only node terms occur, choose one of largest coordinate
$\beta$. Restrict the diagram through $\beta$ and identify histories
equal through that coordinate. The chosen node is now on a single
leaf. Separation puts $f_\beta$, after adding terms from strictly
earlier stages, in the extension before $\beta$, contradicting
activity. The singleton case is immediate as well. This proves
finite linear independence in every diagram, including the large
ones.

In using finite independence this way one may first strengthen
to decide the finite list in a purported relation. A relation uses
only functions of the selected leaves, so it remains forced in
that finite projection. The same applies to the truncation at the
last coordinate when only node terms occur.

In the diagram extension choose finitely many witnessing coordinates
for each finite subfamily, so that scalar linear combinations of
evaluations there give every pattern on that subfamily. Such
coordinates exist by linear independence. In total at most $\mu$
coordinates are used. Since $\lambda$ remains regular, choose
$\xi$ above them and $\zeta$. It suffices to interpolate the
prescribed bits minus evaluation at $\xi$, using earlier coordinates.
For finitely many functions this is linear algebra. Otherwise in
the regular case use $l_\mu$. In the singular case choose an
uncountable successor $\rho<\mu$ at least the number of functions
and use $l_\rho$. Lemma~\ref{interpolate}, applied to the values
of terms on these functions, gives one term $t$ using the witnessing
coordinates. All term trees have size at most $\mu$ and are coded
by at most $\mu$ ordinals. By Lemma~\ref{proj} such codes already
belong to the ground model. Strengthen to decide the chosen term
and pivot. Once the term code is fixed, each decision concerning a
single branch is forced by that branch by projection. The earlier operations on the relevant
products are unchanged because their arities are below $\lambda$ and the diagram adds no sequences
of those lengths.
\end{proof}

\section{Fusion and uniqueness}\label{fusion}
We now add one ladder on which $h$ cannot be homogeneous. Its
terms must work with colourings at many later coordinates. Their
values at the new ladder are not yet known, so a branch will be
chosen by names after the ladder is specified.

\subsection{Scheduling the supports}
Build diagrams for rounds $i<\eta$. Increase sets
$D_i\subseteq[1,\tau)$ of size $<\mu$ so that every coordinate
appearing on a leaf in any round, or in the starting support,
eventually belongs to $D_i$. For regular $\mu$ enumerate the union
of the supports at each round by $\mu$ indices. At round $i$ include
the first $i$ indices from the earlier lists and the starting list,
as well as the earlier requirements. This costs $<\mu$ (use finite
lists at each finite round for $\mu=\omega$). For singular $\mu$
use increasing infinite cardinals $\mu_i<\mu$ cofinal in $\mu$,
with $\mu_i\ge|i|$, and include up to $\mu_i$ indices from each
earlier list, retaining the earlier requirements. The cost is at
most $\mu_i$. All new lists have size at most $\mu$ by the bounds
on diagrams below.

At round $i$ take all assignments of bits to
\begin{equation}\label{bits}
                 \{(\beta,j):j\le i,\ \beta\in D_j\}.
\end{equation}
The label at $\beta$ is its whole string of bits so far. Sharing
of conditions is by the order of the iteration coordinates
$\beta$, and restriction to earlier rounds forgets later bits.
For $\mu=\omega$ these diagrams are finite. For uncountable regular
$\mu$ the number of bits is $<\mu$, giving at most $\mu$ leaves
by $\GCH$. For singular $\mu$ it is $<\mu$ and the number of
leaves is $<\mu$, since $\GCH$ makes $\mu$ a strong limit.
The same bounds apply to the number of nodes and leaf functions.

\subsection{Simultaneous prescriptions}
Maintain a diagram $(p_s^i)_s$ of a common height $h_i$ and a
single term $y_i$ with pivot $\xi_i$. All branches extend their
predecessors and the initial $p$. At successor rounds duplicate
the predecessor conditions for the new labels. New differences
can only shorten the necessary agreement. At a limit round take
unions along the predecessor histories with the supremum height
excluded from the first-coordinate set, as in Lemma~\ref{lift}.
Record these intermediate heights as well. The heights can be
taken to grow strictly between rounds. At limit rounds the
intermediate height, before the next strengthening, supplies the
closed point for the earlier heights. The same applies at limits
of any subsidiary continuous sequences of strengthenings below.

Include $D_i$ in every support and arrange decisions of activity
at every indicated node. This requires at most $\mu$ decisions
and is possible by projections and the bound construction on
diagrams. Use Lemma~\ref{ind} with the following prescriptions on
every leaf $s$.
\begin{equation}\label{desired}
              h_s(y_i)=1,\qquad
              f_\beta^s(y_i)=s(\beta,i)
                    \quad(\beta\in D_i\text{ active}).
\end{equation}
Here $h_s(y_i)$ denotes evaluation of the term on the functional,
and similarly for $f_\beta^s$. Prescriptions at shared nodes agree.
Require the pivot to exceed all preceding heights, the current
intermediate height and the preceding pivots. Strengthen to common
height $h_i>\xi_i$, so the evaluation of every listed $f_\beta$
is already fixed by its entry at this round. All statements in
\eqref{desired} hold on the individual branches. This completes
the recursion.

Put $\delta=\sup_{i<\eta}h_i$. Then $\delta<\lambda$ has
cofinality $\eta$, and the pivots are cofinal in it. At coordinate
zero take the union of the common segments, put $\delta$ in $S$,
give it ladder $(y_i)_{i<\eta}$ and set the new height to $\delta+1$.
This is legitimate. In particular when $\eta$ is uncountable the
intermediate supremum heights at nonzero limit rounds form a club
in $\delta$ disjoint from $S$. Nonreflection at $\delta$ concerns
only ordinals strictly below it.

\subsection{Choosing a branch by names}
\begin{lem}[The selected branch]\label{fuse}
There is a condition $q\le p$ with this first coordinate forcing
$h(y_i)=1$ for every $i<\eta$.
\end{lem}
\begin{proof}
The union of all supports in the construction and all the $D_i$
has size at most $\mu$. Take this union as the support. For each
$(\beta,j)$ define the name
\[
                       s(\beta,j)=\dot a_\beta(\delta,j).
\]
It is a $\Pp_\beta$-name. Each restriction $s_i$ to \eqref{bits}
names a ground-model leaf at round $i$, since the diagram contains
all assignments and the prefix forcing adds no new sequences of
this length. For fixed $i$, the labels strictly below $\gamma$
are already named in $\Pp_\gamma$. The entry and support decision at
$\beta$ of $p^i_{s_i}$ depend only on labels through $\beta$,
hence can be selected in the $\Pp_\beta$ extension. Earlier
entries depend only on earlier labels.

Construct $q$ by induction along its support. Maintain that at
each prefix length $\gamma$ the condition $q\res\gamma$ forces
membership of all the selected prefixes $p^i_{s_i}\res\gamma$
in the generic filter there. At coordinate zero the initial
segment assertion holds by construction. Suppose the prefix
through stages $<\beta$ has been constructed. In its extension
the selected entries at $\beta$, once present, are increasing
by end extension. To see this compare two chosen branches. They
are in the predecessor relation, and the longer round's prefix
belongs to the filter by induction. On the active alternative
the domains are cofinal in $\delta$ because $\beta$ eventually
belongs to all $D_i$. Take their union, and extend by zero at
$\delta$ to reach the common height $\delta+1$. Every earlier
ladder is satisfied by the height bounds. On the new ladder
the value is $a_\beta(\delta,i)$ for every sufficiently large
$i$, by \eqref{desired} and the selected labels. In detail the
entry at round $i$ has height greater than $\xi_i$. Its evaluation
on $y_i$ is a prefix statement forced by the corresponding prefix,
since all extensions must retain that value. Thus the union is
a legal entry. Use its name below the present prefix with any
default elsewhere. On the inactive alternative use the empty
entry.

\step{Limit prefixes}
We spell out the prefix assertion, especially at a limit where
generic filters need not be closed under descending sequences.
Fix a round $i$ and prefix length $\gamma$. Below $q\res\gamma$
a dense set of conditions decides all labels of \eqref{bits}
with first coordinate $<\gamma$, by Lemma~\ref{lift}. There are
fewer than $\lambda$ labels. If $r$ is such a condition, then for
each $\beta<\gamma$ its restriction to $\beta$ already forces
the decisions of labels through $\beta$, since these are
$\Pp_\beta$-names and a contrary prefix strengthening could be
lifted to $r$. Consequently the entry of $r$ at every supported
$\beta$ extends the entry of the now fixed branch, by the recursive
rule defining $q$. Its support includes that of the branch.
Thus $r$ actually extends the fixed branch prefix. This argument
applies at successors, limits and the final length and verifies
the induction invariant by density. The same entrywise verification
gives extension of $p$ (or one may strengthen to decide a single
round's labels).

It follows that the selected condition of every round belongs
to the generic filter. Since each leaf forced the first equality
of \eqref{desired}, $q$ forces all those equalities.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{step}]
The conclusion of Lemma~\ref{fuse} contradicts homogeneity at
$\delta$. Therefore no stage, including the last, adds a nonzero
homogeneous functional. Lemma~\ref{cc} gives existence for all
colourings. The difference of any two uniformizers is homogeneous
by linearity of the terms. This proves \eqref{unif}, and
Lemmas~\ref{lift} and~\ref{cc} give the other assertions.
\end{proof}

\begin{rem}
At $\aleph_1$ only finite interpolation was used. At later steps the
number of histories can be infinite. Mere finite independence
would not allow arbitrary simultaneous prescriptions on those
histories. The calculable functionals from preceding cardinal
steps enter exactly at Lemma~\ref{ind}.
\end{rem}

\section{Iteration through the successor cardinals}\label{outer}

\begin{thm}[Bounded iteration]\label{boundediteration}
Relative to $\operatorname{Con}(\ZFC+\text{there is a strongly
inaccessible cardinal})$, there is a model of $\ZFC+\GCH$
satisfying the hypotheses of Theorem~\ref{criterion}.
\end{thm}

We give details about supports and the singular limits of the
outer iteration. Start in $\mathbf L$ with a first strongly inaccessible
cardinal $\Omega$. This is sufficient for the stated relative
consistency result by passing to the constructible universe of
a model with an inaccessible. In the ground model $\GCH$ holds
and no weakly inaccessible cardinal is below $\Omega$.

Use one step of Proposition~\ref{step} at every uncountable
successor cardinal $\lambda<\Omega$, in increasing order.
Use full support at all limits below $\Omega$, and bounded
support at $\Omega$ itself. Write $P_{<\alpha}$ for the forcing
using cardinal steps strictly below $\alpha$ and $P_{\le\alpha}$
for the version through $\alpha$. At cardinals where there is
no step these coincide. We use names for the witnesses of
Proposition~\ref{extract} as additional parameters for later
stages. This is recursion on a set. We justify simultaneously
that the earlier hypotheses remain true and the sizes used
in the recursion suffice.

\subsection{Tail distributivity}
\begin{lem}[Distributivity of tails]\label{tail}
Over the extension by an initial part, a tail whose first possible
step is $\lambda$ adds no new sequences of ordinals of length
$<\lambda$. This applies also at the final bounded-support limit.
\end{lem}
\begin{proof}
Use the limit strategy of Lemma~\ref{lift} in each factor.
Explicitly, in a descending construction with fewer than $\lambda$
moves, at successor moves strengthen arbitrarily and at nonzero
limit moves take bounds coordinate by coordinate. At a coordinate
the already constructed prefix forces the earlier entries to follow
that coordinate's strategy at all earlier limits, by the use of
names at those limits. Hence the strategy supplies an entry extending
them all. The bound rule of Lemma~\ref{lift} allows repeated heights
and trivial entries. It can be taken to return the top condition
on a constant sequence of top conditions. All limits below
$\Omega$ use full support. At the final limit the union of the
supports in a construction of the indicated length is still bounded,
since $\Omega$ remains regular after each proper initial segment
by the size bounds below. Now meet the dense requirements deciding
the terms of a sequence, taking a final bound when necessary.
\end{proof}

\subsection{Cardinal preservation at successor and limit stages}
\begin{lem}[Sizes and preservation]\label{outerpres}
For every infinite cardinal $\gamma<\Omega$, $P_{\le\gamma}$
has density at most $\gamma^+$. All the initial segments preserve
cardinals and $\GCH$. Each stage of the recursion is defined
under the hypotheses of Proposition~\ref{step}.
\end{lem}
\begin{proof}
Induct on the cardinal stages. At a successor $\lambda=\mu^+$
the earlier forcing has density at most $\mu^+=\lambda$.
The new factor has a dense enumeration of length $\lambda^+$ in
the earlier extension. The number of earlier names needed for
indices in that enumeration, up to forced equality, is at most $(\lambda^+)^\lambda
=\lambda^+$, using maximal antichains in a fixed dense subset.
We may include a default top element. A name for an entry
defined only below a condition can be made total by giving it
the top value off that cone. Thus there is a fixed ground-model
list of at most $\lambda^+$ names such that every allowed entry
can be \emph{strengthened} below its prefix to a name from this
list. Namely choose a name for the index of a stronger element of
the dense enumeration, and use an equivalent index name from the
antichain list. We keep the original forcing for the limit strategy.
The lists are used only for the density estimate. The stage itself preserves cardinals
and $\GCH$ by Proposition~\ref{step}. Earlier systems and their
calculations remain valid by Lemma~\ref{tail} because their full sets of
assignments and right-hand sides are coded by sequences shorter
than the first later step.

\step{Singular limits}
Let $\gamma<\Omega$ be an uncountable limit cardinal. It is
singular in the ground model. The number of full sequences
of the chosen names below $\gamma$ is at most
$\gamma^\gamma=2^\gamma=\gamma^+$. To obtain the required dense set,
replace in increasing order each entry by a name from its list
forced stronger under the new preceding prefix. The resulting
condition extends the original one, including at a full-support
limit. Higher cardinals starting at
$\gamma^{++}$ are preserved by size. Every sequence of length
$\sigma<\gamma$ is already present in an initial segment through
some successor $\rho<\gamma$ with $\rho>\sigma$, by
Lemma~\ref{tail}. Thus smaller cardinals, their power sets and
the cardinality and cofinality of $\gamma$ are preserved.

We check $\gamma^+$ and the power set of $\gamma$ separately.
Let $\delta=\cf\gamma$ in the ground model and take successor
cardinals $\rho_i<\gamma$ cofinal in $\gamma$, $i<\delta$, with
$\rho_0>\delta$. If $f:\gamma\to(\gamma^+)^{\mathrm{ground}}$,
then $f|\rho_i$ lies in the extension through $\rho_i$ and is
bounded by an ordinal $\alpha_i<(\gamma^+)^{\mathrm{ground}}$
there. Take the least such bounds. The sequence of bounds has
length $\delta$, hence is already present in the extension
through $\rho_0$. Its supremum is still below the ground
$\gamma^+$. Thus $\gamma^+$ remains regular and is not collapsed.

For each $i$, fix in advance a name in the extension through
$\rho_i$ for an enumeration of its subsets of $\rho_i$ of length
$\rho_i^+$. These enumerations suffice also at the limit for
subsets of $\rho_i$. Every subset of $\gamma$ is coded by the
sequence of least indices of its restrictions. All these
$\delta$-sequences of ordinals below $\gamma$ are present through
$\rho_0$. There are at most $\gamma^\delta\le 2^\gamma=\gamma^+$
of them there. This proves $\GCH$ at $\gamma$. For all larger
cardinals the density bound $\gamma^+$ gives the usual nice-name
count. Thus $\GCH$ is preserved at the limit without assuming a
$\gamma^+$-chain condition at that limit.

The induction starts with the trivial forcing through $\aleph_0$.
No new regular limit cardinal can appear since earlier cardinals
are preserved and old cofinal sequences remain available. The
distributivity argument and the induction here apply together
to each initial segment, using only the strategies of previously
defined factors. This proves the claims.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{boundediteration}]
Let $G$ be generic for the full iteration with the specified
bounded supports at $\Omega$. Every sequence of length
$<\Omega$ appears in an earlier extension by Lemma~\ref{tail}.
Each such initial forcing has size, up to density, $<\Omega$.
It follows that $\Omega$ remains regular. All smaller cardinals
and their power-set sizes are preserved by Lemma~\ref{outerpres}
and the same tail argument. Thus $\Omega$ remains strongly
inaccessible, and
\[
                            M=V_\Omega^{\mathbf L[G]}
\]
satisfies $\ZFC+\GCH$.

For each uncountable successor cardinal $\lambda$ of $M$,
the system and calculation of Proposition~\ref{extract} persist in
$M$ because no later step adds sequences of length $\lambda$.
All their codes have rank below $\Omega$, using ordinal index
sets and the ordinary set codings of the operations. In particular
the $\aleph_1$ system is still available. Applying
Corollary~\ref{all} inside $M$ gives (U). Theorem~\ref{criterion}
now gives both assertions.
\end{proof}

\section{Removing the inaccessible bound}\label{class}
We present a second version of the consistency argument. The
set-length proof of Theorem~\ref{boundediteration} does not depend on this section.

\begin{thm}\label{zfc}
If $\ZFC$ is consistent, so is $\ZFC+\GCH$ together with the
hypotheses of Theorem~\ref{criterion}.
\end{thm}

We give the class-forcing details since the limit strategy in
Lemma~\ref{lift} need not give a closed dense set. The model
argument follows the method for progressively closed iterations
in \cite[Appendix A]{Rei}. Here the bound strategy suffices for
meeting a set of dense requirements. We use definable classes
with set parameters, and all statements about definability of
forcing are for each fixed formula.

\begin{proof}
\proofpart{The ground and the initial segments}
It suffices to start with $\ZFC+V=\mathbf L$ and no strongly inaccessible
cardinal. This theory is consistent relative to $\ZFC$, by passing
to $\mathbf L$ and, if necessary, cutting at its first inaccessible.
In this ground there are no weakly inaccessible cardinals either.
Run the same ordinal-indexed recursion through all uncountable
successor cardinals, with full support at each set limit and
set-sized conditions, thus bounded support in the ordinals.
Make choices of names, bookkeeping and strategies definably
using the canonical well-order of $\mathbf L$. At each step the earlier
forcing is a set. Use its ordinary forcing relation to choose
names for the next factor and its witnesses. All initial
segments are obtained by set recursion, with the same choices
on overlaps. As usual restrict names at a coordinate to a set
of representatives using antichains, including a top condition.
This defines a class iteration $P$ with a chain of complete set
initial segments. Lemmas~\ref{tail} and~\ref{outerpres} apply
to each set initial segment.

\proofpart{Factoring at an initial segment}
Fix a set initial part $P_{\le\gamma}$. In its generic extension
the remaining iteration is definable from the ground construction
and the initial generic. It is the union of the ordinary quotient
iterations to later set stages. We recall why the full-support
convention matters here. Factor at the given cut by the usual
two-step iteration isomorphism at a successor and take the
full sequence of remaining entries at a set limit. A name over
the initial part for a condition of the remaining iteration of
a fixed length can be converted back to a condition of the
original iteration, below a prefix forcing membership. Recursively
translate the names at the successive coordinates by the two-step
name translation, extending by a default off the cone below the
prefix. At a limit take their sequence, which is permitted by
full support. If the assigned coordinate names have been restricted
to representatives, replace them by forced equal ones. This gives
the usual dense equivalence with the two-step forcing at each
bounded length, compatibly with restriction. The union of these
tail iterations is the tail used here. Every set-sized sequence
of tail conditions has bounded lengths in the intermediate model.

A generic meeting the definable dense classes of $P$ gives a
generic at the initial part and one meeting all definable dense
classes of the tail over that intermediate model. For the latter
assertion take a definition with parameters named over the initial
part. Some prefix in the initial generic forces density, using
ordinary set forcing for the first-order formula saying that the
defined class is dense in the defined tail. Below this prefix,
extend any given condition to meet the class by choosing a name
for a stronger tail condition there. Strengthen the prefix if
needed to bound its length by a fixed ordinal, and translate
back as in the preceding paragraph. This describes a definable
dense class below the prefix in the original forcing. This
argument applies to every such definition.

\proofpart{The truth lemma for the union}
In the extension take the union of the set-stage extensions.
Every set name, including all its subnames, is supported in some
bounded initial segment. Atomic forcing for a tuple of names and
a condition can be read in any set segment containing them, since
later projections are complete and membership and equality of old
sets are unchanged. For each fixed formula define forcing from
this atomic relation by the clauses for conjunction, negation
(no extension forces the formula), and existential quantification
(density below the condition of extensions forcing an instance
with a set name). These are first-order definitions by a finite
recursion on the formula. They are monotone and satisfy the
usual truth lemma for the union. For negation use the definable
dense class deciding the subformula. For an existential statement
use the density of named witnesses in the forward direction and
a name for an actual witness in the reverse direction. This
argument works for the tail as well, since it is again a definable
union of complete set stages.

For clarity, the existential clause is the first-order formula
\[
  \forall q\le p\ \exists r\le q\ \exists\sigma\
  \big(\sigma\text{ is a set name and }r\forces\varphi(\sigma,\vec\tau)\big).
\]
Here the forcing relation on the right has already been defined for the
subformula, and every variable ranges over sets. If a member of the
generic forces the displayed clause, the defining dense class below that
condition gives a witness in the union. Conversely, if a witness exists
in the union, its bounded name and the induction hypothesis give a
condition in the generic forcing an instance, and hence the existential
statement. For negation the deciding class is dense because below each
condition there is either an extension forcing the subformula or no such
extension. This argument uses no recursion of class length on formulas.

\proofpart{Separation and Replacement}
Fix a set $a$ and the parameters of a formula at some stage.
Move to the extension through a successor cardinal $\gamma$ large
enough that $a$ has an enumeration there of length $\le\gamma$.
The tail begins at $\gamma^+$ and has the limit strategy for
constructions of length $\le\gamma$ by Lemma~\ref{tail}. This
strategy applies to a set-length play even when the successive
moves mention unboundedly increasing set stages. At a limit of
the play so far their lengths have a set supremum, and one uses
the coordinate strategies up to that length. Unused coordinates
can be kept trivial.

For each member of the enumeration impose one requirement deciding
the formula, choosing a name for a witness when a specified
existential statement is forced. From any tail condition one can
meet the whole list and take a bound. Indeed each successor choice
can be made definably by the well-order of the intermediate model
obtained from least constructible names and the initial generic.
Set recursion and Replacement in this intermediate model apply.
The truth lemma definitions just given make the class of conditions
with such a list of decisions and names definable and dense.
The tail generic therefore meets it. For Separation, keep precisely the indices on which the list
forces the formula. This subset of the enumeration belongs to
the intermediate model. Its image in $a$ is the desired subset
by the truth lemma. In the functional case for Replacement,
all the chosen witness names occur together at a bounded stage
and their values give the desired image set. This verifies both
schemes in the union.

\proofpart{Power sets and the conclusion}
For the same $a$, every subset appearing in the union already
appears through $\gamma$, by applying the tail distributivity of
Lemma~\ref{tail} to each further set stage. Thus the power set
exists in the union. Choice follows from a well-order at a set
stage, and the remaining elementary axioms follow from the
transitive union or the same bounded-stage argument. Cardinals
and $\GCH$ are preserved by the set-stage calculations. All
witnesses to the calculability of the $l_\lambda$ persist, since
each statement involves only assignments of a fixed set size
and the tails starting after the corresponding stage add none.
Consequently (U) holds by Corollary~\ref{all}, and
Theorem~\ref{criterion} applies.

\proofpart{Relative consistency}
One may start with a
countable model of the indicated ground theory, meeting its
definable dense classes externally. No transitivity assumption
is required. In this formulation set-stage extensions are the
usual quotients of names with their membership relations and
the union is their direct limit under the canonical
end extensions. For example, a member of an old name in a later
stage is represented by a subname at the old stage, by the atomic
forcing theorem there. Thus no new elements are added to an old
set. Every nonempty set has a membership-minimal member chosen at
a set stage, which verifies the internal Foundation axiom even in
this reading. The truth-lemma induction above is external on
each standard formula. The set-stage recursions, strategies and
size bounds are internal to the respective models.
\end{proof}

\section{The three models}\label{models}
To separate homological realization from existence we stop the
forcing after its first step. We need prediction at all higher
regular cardinals, including the boundary $\aleph_2$.
\begin{lem}[Diamond at the boundary]\label{smalldiamond}
Assume the ground model is $\mathbf L$. Let $\lambda$ be regular uncountable
and let $\Pp$ have size at most $\lambda$ and satisfy the
$\lambda$-chain condition. In the extension
$\diamondsuit_\lambda(T)$ holds for every stationary
$T\subseteq\lambda$.
\end{lem}
\begin{proof}
First, in the ground model, any family of at most $\lambda$ stationary
subsets of $\lambda$ has disjoint stationary refinements. Indeed every
stationary $U$ has $\lambda^+$ stationary subsets with pairwise
nonstationary intersections. Use Jensen's $\diamondsuit_\lambda(U)$ \cite{Jen} on
$\lambda^+$ distinct subsets of $\lambda$ and take their sets of
correct guesses. Two such sets meet only on a bounded set.

Process the family in order. For each member keep a reserve of
$\lambda^+$ many stationary subsets, all reserves pairwise almost
disjoint modulo the nonstationary ideal. If the next member meets
some reserved piece stationarily, remove that piece from its old
reserve and split the stationary intersection into $\lambda^+$ new
pieces as above. Otherwise split the next member itself. At most
$\lambda$ removals ever occur, so every reserve still has size
$\lambda^+$ at the end. Take one piece per member. Remove from each
the intersections with earlier choices, fewer than $\lambda$ many
nonstationary sets. This proves the refinement assertion.

Fix $p\forces\dot T$ stationary. For each $q\le p$ in the ground
model let
\[
           S_q=\{\alpha<\lambda:\exists r\le q\
                             (r\forces\alpha\in\dot T)\}.
\]
It is stationary since otherwise $q$ would force $\dot T$ to miss
a ground-model club. Take disjoint stationary refinements $U_q$
and use a diamond sequence separately on each $U_q$. Encode nice
names for subsets of $\lambda$ as subsets of $\lambda\times\lambda$
using a fixed enumeration of the forcing. At $\alpha\in U_q$ decode
the guess below $\alpha$ and evaluate the resulting partial name
with the generic filter. Put the empty set at unused positions.

To verify the single resulting sequence, take any $q\le p$, a name
for a subset of $\lambda$ and a name for a club. The club contains
a ground-model club forced by $q$. Indeed the $\lambda$-chain
condition bounds the possible values of the next point above
each ordinal, so we may take closure points of the bounds. On another club, the fixed pairing function respects
initial segments and all antichains deciding membership below
$\alpha$ have indices below $\alpha$. This uses regularity and the
strict chain condition, even when $|\Pp|=\lambda$. Choose
$\alpha\in U_q$ in both clubs where the ground-model guess is correct.
As $\alpha\in S_q$, some extension of $q$ forces $\alpha\in\dot T$.
It forces a correct guess at a point of the named club. This proves
the assertion by density.
\end{proof}

\begin{lem}[One invertible system suffices for separation]\label{justone}
Assume there is a bijection of the form \eqref{matrix} with
$|S|=|V|=\aleph_1$. For the coefficient $E$ in
Section~\ref{countable}, there are spectra of size at most
$\aleph_1$ with identical smash acyclics and different membership in
$\Ac(E)$. One of the two spectra is countable.
\end{lem}
\begin{proof}
Take $L=k^{(S)}$ and $H=k^{(V)}$ and use the maps $r_n$ defining
the system. Then $\tau_r$ is bijective, since applying $\theta$
in every row is an isomorphism. Lemma~\ref{newboundary} puts
$X(r)$ in $\Ac(E)$. On the other hand $T_x\notin\Ac(E)$ by the
same lemma with $L=k$, $H=0$.

The triangular matrix defining $X(r)$ gives a triangle
\[
 H[T_y]\longrightarrow X(r)\longrightarrow L[T_x]
                     \longrightarrow\Sigma H[T_y].
\]
The composite of $L[T_n]\to X(r)$ from the generator wedge and
the map to $L[T_x]$ is the telescope structure map. After smashing
with any spectrum every homotopy class of the third term therefore
lifts to the second, since it is represented at a finite stage.
The boundary induces zero in every degree. As $H$ and $L$ are
nonzero, $X(r)$ and $T_x\vee T_y$ have the same smash acyclics.
The latter has a retract $T_x$, hence does not lie in $\Ac(E)$.
The sizes follow from the presentations by wedges and the countability
of the homotopy groups of $\BP$.
\end{proof}

\begin{proof}[Proofs of Theorems~\ref{A} and~\ref{three}]
The first model is $\mathbf L$. By Theorem~\ref{pos} every
coefficient $D$ gives a class generated in size at most $\|D\|$.
For countable $D$, Proposition~\ref{compare} identifies this class
with the one killed by smashing with its character dual.

For the second model use just Proposition~\ref{step} with
$\lambda=\aleph_1$ over $\mathbf L$. The forcing has a dense
suborder of cardinality at most $\aleph_2$ with the
$\aleph_2$-chain condition, so Lemma~\ref{smalldiamond}
applies at every regular $\lambda\ge\aleph_2$.
Theorem~\ref{pos} now gives the bound $\max(\aleph_1,\|D\|)$
for every $D$, and all the localizations exist. At this first
step Proposition~\ref{extract} gives the required invertible
system. Lemma~\ref{justone} precludes a homological realization of
$\Ac(E)$, since membership in any homological class depends only
on the smash acyclics of the source. By Proposition~\ref{compare}
the countable members do not generate $\Ac(E)$, proving sharpness.

For the last model use Theorem~\ref{zfc} and then
Theorem~\ref{criterion}. A homological kernel admits localization
by \cite{Bo}, and so does a kernel generated by a set by \cite{Nee}.
Both possibilities are excluded by failure of a weak coreflection
at $Y$. The constructions are relative to the consistency of
$\ZFC$ and preserve $\GCH$ in the indicated grounds. Proposition~\ref{smallpairs} applies also in the first two models
with the same bounds on $\rho$ used for spectra. This proves
both assertions.
\end{proof}

The middle model separates the two questions even for this one
coefficient. The last row uses a different feature of the construction.
The size of a proposed source of a weak coreflection is itself a
parameter in the choice of a test. A single invertible system at
$\aleph_1$ supplies the separation, whereas unboundedly many arities
supply the obstruction to every proposed source.

\section{Open questions}
\begin{ques}[Spaces]
Is it consistent with $\ZFC$ that some generalized cohomology
theory admits no localization on simplicial sets?
\end{ques}
Proposition~\ref{boundedabove} rules out the coefficient of
Theorem~\ref{three}. Any witness $D$ must have $D/p$ unbounded
above for at least one prime $p$.

\begin{ques}[The size of the coefficient]
If every countable spectrum $E$ admits $E^*$-localization on
spectra, does the same follow for every spectrum $E$?
\end{ques}
Theorem~\ref{A} supplies a countable witness in one model.

\end{document}